\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{pdfauthor={Kunal Tyagi},colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={Memory for past edits},
pdfsubject={Recurrent computation, intervention and information rates}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\DA}{\mathsf{DA}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Alphab}{\mathcal A}
\newcommand{\Act}{\mathcal D}
\newcommand{\prof}{\mathcal P}
\newcommand{\logb}{\log_2}

\newcommand{\bent}{h_{\mathrm b}}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries Memory for past edits\par}
\vspace{.45em}
{\large What must a recurrent model retain after it has read a sequence?\par}
\vspace{.55em}
{\normalsize\bfseries Kunal Tyagi}\quad{\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}\par
\vspace{.25em}
{\small 1 January 2027}
\end{center}
\begin{abstract}
A recurrent state can suffice for all future continuations yet forget almost everything needed to correct one past token. How many bits should survive before the edit is known? For a finite transition system and any stationary input, we characterize the rate for the edited product and for any regular terminal label. Separate vanishing errors cost the same in rate as recovering the entire answer table. The proof moves witnesses for attainable products into short boundary windows, even when edits violate source constraints. We give fixed-error laws for local edits and for separated parity queries, and connect the first positive rate to learning, threshold approximation and the difference between typical and worst-case histories. Deletion with a blank leads to a two-variable logic criterion. Requiring literal truncation without extra disclosure can multiply storage by the number of budgets.

For continuous recurrences we prove a fixed-initial-state isometry criterion and sharp simultaneous bounds for selective gates with controlled writes, including terminal gradients. On five 16,384-token windows, replay of the first selective layer of a pretrained Mamba-2 model retained at most 689 token IDs for up to five deletions. A contraction bound covers all such deletions in real arithmetic. The largest discrepancy in 60 recorded comparisons was below $1.30\times10^{-6}$. In a separate 24-layer test both 689 and 4,096 IDs replayed from zero failed the output tolerance on every one of 30 edits. Only a valid prefix cache reproduced the full logits to that tolerance.

\end{abstract}

\section{The question that arrives after the sequence}
Consider the running parity of a binary stream. One bit answers the current question and remains sufficient after every continuation. If we later ask for the parity with entry $i$ omitted, the two parities reveal that entry. A system able to answer for arbitrary $i$ must have retained a random access code for the stream. In contrast, with an OR in place of parity, the addresses of the first two ones suffice for every one-deletion question. Both machines have two states.

This difference persists for a known model, unlimited training data and arbitrarily expensive decoding. What changes is the interface between the history and its future use. We study an encoder that must finish reading the history before it learns the requested changes. It cannot read the discarded tokens. In particular a request to omit a position supplies no copy of its contents.

\smallhead{Example of a quantitative answer.}
A recurrence tracks the first and last three bits and whether the number of occurrences of $1111$ is odd. It counts overlaps. There are 135 possible products, so eight bits handle any future concatenation. On independent fair bits, storage for one arbitrary overwrite costs between $.609224$ and $.609340$ bits per input bit asymptotically. Two cost between $.97988751$ and $.97988753$. Three require the full bit per input bit. These are bounds on an information rate, derived in Section~\ref{sec:windows}.

\smallhead{Why this matters for learning.}
On uniform binary inputs, Section~\ref{sec:learning} gives two possibilities. Passive labels suffice to learn all bounded overwrites with high probability using just the ends of a word. Or even one random overwrite with small error costs linear storage, and tests of bounded total threshold degree cannot approximate the clean product.

\smallhead{Reading guide.}
Section~\ref{sec:source} develops the source rates, including arbitrary terminal readouts and constrained processes. Sections~\ref{sec:worst}--\ref{sec:nest} ask what a single representation must do on every history. In Section~\ref{sec:affine} the output changes to a continuous state at one initial point. Readers interested in selective recurrent layers can go directly there after the model. Figure~\ref{fig:mamba} separates replay measurements from a stronger recalculation on the saved decay data.

\section{Model and scope}\label{sec:setup}
Let $\Alphab$ be a finite nonempty alphabet, $M$ a finite monoid with identity $1$, and $\phi:\Alphab^*\to M$ a surjective morphism. Write products in reading order. A finite deterministic recurrence induces such a product by composing the maps of its state set. The output here is the \emph{entire transition}, equivalently the effect at every initial state. This permits reuse at a different incoming state and is stronger than one terminal label. Section~\ref{sec:readout} treats arbitrary readouts and Section~\ref{sec:scalar} gives a structural test for binary labels.

Let $\Act$ be a fixed finite set of maps $\Alphab\to\Alphab$ containing the identity. Write $q=(q_1,\ldots,q_n)$, $q w=q_1(w_1)\cdots q_n(w_n)$, and let $|q|$ count nonidentity positions. An overwrite sets a position to a specified letter. A deletion sets it to a neutral letter when one is present. Theorems~\ref{th:source}, \ref{th:readout} and \ref{th:worst} also allow a table of action outputs in $M$, so one can return the identity for deletion without a neutral input. Across all requests, positions always refer to the original word. Repeating a request does not commit it to the state.

\begin{equation}\label{eq:prof}
 \prof_t(w)=\big(\phi(qw): |q|\le t\big),\qquad
 N_t(n)=|\{\prof_t(w):w\in\Alphab^n\}|.
\end{equation}
We call this vector the profile. We charge the bits of a message retained from the word. The length $n$, model, edit budget $t$ and independent public coins are free. Unless specified, $t$ is fixed while $n$ grows. A decoder sees the message, a request and public information. It may randomize. The worst-case error is the maximum over words and requests of the probability of a wrong product. For a source, take the maximum over fixed requests of the probability over the source and coins. A simultaneous guarantee controls even a request selected after seeing the word. A theorem allowing a separate error on each request does not promise that stronger guarantee for a given decoder.

Rates use base-two logarithms and fixed-length storage, taking the infimum of limiting upper bits per letter among schemes with vanishing error. We distinguish storage of a final message from work space and time, and state when a summary can be maintained online. The proofs place no bound on preprocessing a fixed transition table. Even quantized neural states can induce extremely large tables. Section~\ref{sec:affine} instead uses the geometry of the token maps for unquantized states.

\smallhead{Three comparisons.}
A product tree keeps a linear number of summaries and permits fast point updates~\cite{dynamic}. Prefix-Monoid Excision~\cite{pme} develops this route for affine recurrent layers. It already handles noncommutation and singularities. We ask when the entire history can be represented using fewer bits. Sliding windows~\cite{slide} and out-of-order evaluation~\cite{oo} ask different questions of a finite machine. Parity costs constant space in out-of-order evaluation. Deletion by address alone changes its cost to linear. Learning--unlearning algorithms~\cite{unlearn} already study memory for subsequent bounded deletion requests, including compression of witnesses. Here the output is a revised ordered computation with fixed weights. We make no claim of privacy, erasure of training data or causal identification in a physical system.

\smallhead{Method.}
For a split $w=uv$, any query restricts to two smaller queries. Multiplying their answers gives the answer on $w$. Thus profile equality at equal lengths is a congruence. This gives upper bounds almost immediately. The difficulty with the converse is that a length-$n$ profile may have order $n^t$ entries. Taking a union bound over them can invalidate the claim. Our arguments recover the profiles of \emph{fixed} blocks using a few intact occurrences of an idempotent, an element $e$ with $e^2=e$. We take the large-block limit only after the decoding error has vanished.

\section{Storage under a source}\label{sec:source}

The product of edited blocks determines the answer to every joint request. The converse faces two obstacles. Multiplication can erase information about a block, and the source can forbid every convenient cancellation word in the ambient monoid. We first recover block products using multipliers chosen from actual contexts. For a terminal readout we will instead recover just the distinctions that the exteriors of a block can test.

\begin{theorem}[Source rate]\label{th:source}
Let $X$ be stationary and ergodic on $\Alphab$. For the full product after at most $t$ edits the optimal rate is
\[
 R_t=\lim_{b\to\infty} b^{-1}H(\prof_t(X_1^b))
     =\inf_{b\ge1} b^{-1}H(\prof_t(X_1^b)).
\]
No support assumption is needed. Each marked position may even contribute an arbitrary specified function of its letter into $M$. For a stationary mixture of ergodic components $\theta$, let $r(\theta)$ denote this formula on the component. Fixed-length storage costs $\operatorname{ess\,sup}_\theta r(\theta)$, expected prefix-coded storage $\E r(\theta)$. Both results allow separate errors and are attained in rate with simultaneous recovery. For a stationary irreducible finite hidden Markov source,
$0\le H(\prof_t(X_1^b))-bR_t\le C$ uniformly in $b$.
\end{theorem}

\begin{proof}
Write $H_b=H(\prof_t(X_1^b))$. Concatenation and stationarity give $H_{b+c}\le H_b+H_c$ and the limit.

\smallhead{Coding.}
At fixed $b$, divide a word into disjoint length-$b$ blocks at each of the $b$ possible phases. Describe the phase, fewer than $2b$ leftover letters and a histogram of profiles. This costs $O_b(\log(n+2))$ bits. Given a histogram with $m$ blocks and empirical distribution $\hat p$, the block sequence can be indexed in at most $mH(\hat p)+1$ bits by the multinomial bound. Use the shortest of the phase descriptions. The count-weighted average of the normalized histograms is the empirical distribution of all length-$b$ windows. It converges almost surely to the component law by the ergodic theorem. Entropy concavity bounds the shortest normalized length by the component's $H_b/b+o(1)$. A single phase need not be ergodic under the shift by $b$.

Take the shortest prefix-free description over $1\le b\le n$, with a logarithmic header and a raw escape. On the common probability-one event for the countably many fixed $b$, the limiting upper rate is at most $r(\theta)$. The raw option bounds the normalized length, giving the expected-rate upper bound. Capping above the essential supremum gives vanishing overflow with no component index.

\smallhead{Cancellation at full support.}
The least nonempty two-sided ideal $K$ of $M$ exists because the product of two nonempty ideals is contained in their intersection. Pick an idempotent $e\in K$ by taking a positive power. Then $G=eMe$ is a group with identity $e$. Indeed $MgM=K$ for $g\in G$, so $e=agb$ for some $a,b$, whence $e=(eae)g(ebe)$. In a finite monoid every factor of a product equal to the identity is invertible. For arbitrary $L,R\in M$,
\begin{equation}\label{eq:cancel}
 g=(eLe)^{-1}\,[e(LgR)e]\,(eRe)^{-1}.
\end{equation}
Fix a nonempty $z$ of product $e$. If $e=1$, then $M$ is a group and a power of any letter suffices. With full support, long ends of a block typically contain enough copies of $z$ for one to survive on each side of any edits (Figure~\ref{fig:guards}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\fill[navy!6] (0,0) rectangle (12,.72);
\foreach \x in {1.5,2.4,3.3,7.8,8.7,9.6}{
\draw[white,fill=pine!15] (\x,0) rectangle +(0.9,.72);
\node[pine] at (\x+.45,.36) {$z$};}
\foreach \x in {1.5,8.7}{
\draw[clay,very thick] (\x+.16,.1) -- (\x+.74,.62);}
\foreach \x in {3.3,7.8}{\draw[pine,thick] (\x,0) rectangle +(.9,.72);
\node[pine] at (\x+.45,1.04) {$e$};}
\node at (.75,.36) {$\cdots$};
\node at (11.25,.36) {$\cdots$};
\node[navy] at (6,.36) {edited middle $A$};
\draw[navy] (3.3,-.1)--(3.3,-.27)--(8.7,-.27)--(8.7,-.1);
\node[navy] at (6,-.57) {$g=eAe$};
\node at (1.65,-.49) {$L$}; \node at (10.35,-.49) {$R$};
\node[pine] at (2.28,1.04) {intact};
\node[pine] at (9.72,1.04) {intact};
\end{tikzpicture}
\caption{Two protected ends at budget two. Three disjoint copies in each end suffice even if both marks fall on one side. The global response is $LgR$. Equation~\eqref{eq:cancel} recovers $g$ from this response and known exterior products. Under support constraints the two surviving words can have different products.}\label{fig:guards}
\end{figure}

\smallhead{Cancellation on the support.}
A chain forbidding $11$ never visits the absorbing element recognizing a violation. Adjoining a forbidden-transition sink can thus place the entire least ideal outside the observed language. Instead, on one ergodic component choose two positive-probability words whose products $a,c$ minimize $|Ma|,|cM|$, respectively, among supported nonempty words. This use of ideals relative to the support is related to~\cite{berge}. For any \emph{clean} contexts occurring alongside the words,
\[
 MLa=Ma,\qquad cRM=cM.
\]
In each case inclusion in one direction is automatic and the smaller ideal is generated by a supported product. Find $u,v\in M$ with $uLa=a$ and $cRv=c$. Thus $u(LaAcR)v=aAc$ even when the middle product $A$ is unsupported.

Divide into $m=\lfloor n/b\rfloor$ full blocks. Supply the remainder, every clean block product and the first and last $w$ letters of each block, $2w<b$. For each local request, find unmarked subwords in the exposed ends admitting the two multipliers, by exhaustive search using the clean exterior. On any failure send the whole block. Otherwise ask the global decoder only for the marks strictly between the selected subwords. Recover the protected product and reapply the omitted exterior edits using exposed letters. Dropping the exterior marks is essential because a forbidden edit there might annihilate the answer.

Each end contains $t+1$ disjoint occurrences of its chosen word with probability tending to one by positive frequency and stationarity. The combined failure probability is bounded by $\delta_w\to0$ uniformly in the block position and length, after averaging over components. The minimizing words can be chosen measurably by length and lexicographic order. The actual multiplier test needs no component label.

\smallhead{Accounting.}
Let the message have $s_n$ bits and error $\eps_n$. All possible decoder calls for one block lie in a fixed list of $Q_b=\sum_{j=0}^{\min(t,b)}\binom bj(|\Act|-1)^j$ requests. Even conditioned on any component event $E$ of positive mass $\lambda$, the probability of any error in that list is at most $Q_b\eps_n/\lambda$. Fano's inequality for each fixed-size profile and conditional subadditivity give
\[
 n\E[r(\theta)\mid E]\le H(\prof_t(X_1^n)\mid E)
 \le s_n+b\logb|\Alphab|+
 m\big(\logb|M|+(2w+b\delta_w/\lambda)\logb|\Alphab|+o_b(1)\big).
\]
The lower bound conditions further on $\theta$. In the upper bound the flags are determined by the exposed data, and public coins are independent. Take $n\to\infty$, then $b\to\infty$ for fixed $w$, then $w\to\infty$. Choose events approaching the essential supremum. For expected prefix length use the entire space for $E$ and the entropy bound on expected message length.

\smallhead{Finite-block bias.}
For the hidden Markov assertion, allow a finite stationary irreducible chain with letter-labelled edges and $s$ states. Scan inward in the two half-blocks until $t+1$ disjoint guard copies have been consumed. From every hidden state a bounded path can produce the chosen word with a uniformly positive probability. Repeating in chunks gives finite mean waiting time, also for the reversed stationary chain. Send the consumed strings, unary lengths and base product, or the raw block on failure. The expected cost per block is uniformly bounded by $C_0$, since $b\,\Pp(T>\lfloor b/2\rfloor)\le 2\E T$ for each waiting length. With the global profile this recovers all local profiles. Across each cut, the hidden state bounds mutual information by $J=\logb s$. The chain rule therefore gives
$mH_b\le H_{mb}+mC_0+(m-1)J$.
Let $m$ grow.
\end{proof}

\subsection{Can several edits reveal information that no single edit reveals?}

Write $C(w)=e\phi(w)e$. A single edit on a word is compared with the unedited word by its group ratio
\[
 D_q(w)=C(qw)\,C(w)^{-1}.
\]

\begin{theorem}[A one-edit test]\label{th:single}
For full-support iid input and any fixed $t\ge1$, $R_t>0$ exactly when two words of equal length have different ratios for the same one-position request. Thus $R_t>0$ if and only if $R_1>0$. With at least one constant overwrite among the actions the test simplifies to whether $C(w)$ can differ on two words of equal length.
\end{theorem}

\begin{proof}
If the ratios agree, each multiplier depends only on the length, position and map. Apply several edits in sequence. Since the maps preserve positions and the intermediate words belong to the input alphabet, $C(qw)$ is determined by $C(w)$ and the request. For a good long word, store the two guards and its product. Given any query, use intact copies in the guards and~\eqref{eq:cancel} on the original product to find the middle group element. The multiplier rule gives its edited value. Handle edits outside this middle directly. The guards may grow arbitrarily slowly with length for vanishing failure, proving zero rate.

If a ratio differs on $u,v$, take a common exponent $r$ of $G$. The two equal-length blocks
\[
             (zuz)^r,\qquad (zvz)^r
\]
have product $e$. Apply the distinguishing request inside the first inner copy. The two products become $D_q(u),D_q(v)\in G$, hence remain distinct inside \emph{any} exterior products by~\eqref{eq:cancel}. Tile by these block lengths $b$. Reveal every block except that either of the two alternatives is denoted by the same flag, and reveal the short tail. The unreported base products are known. A query within a flagged block identifies its hidden choice. If the two block probabilities are $p_0,p_1$, conditional independence gives
\[
 R_1\ge\frac{p_0+p_1}{b}\,\bent\!\left(\frac{p_0}{p_0+p_1}\right)>0 ,
\]
where $\bent$ is binary entropy.

Finally, if $C$ is determined by length, all ratios are trivial. Otherwise overwrite two equal-length words successively toward the same constant word. At some step $C$ changes on at least one path. The words before and after that step have different ratios for that same overwrite, which fixes the latter.
\end{proof}

\smallhead{Finite decision.}
One can read two words synchronously and track the pair of original products, the pair of edited products and a flag for whether the one action has occurred. There are at most $2|M|^4$ vertices. With a constant replacement the two original products alone suffice. The group in the theorem is taken in the \emph{generated} monoid. Adjoining an unreachable absorbing zero would give the wrong test.

\smallhead{Examples and quantifiers.}
In a group even one fixed overwrite of product $c$ recovers every letter product from the profile. Proceed left to right. If the previous product is $L$ and the current letter product is $x$, the unedited product times the inverse of the edited one equals $Lxc^{-1}L^{-1}$. For a known translation in an abelian group the change is instead independent of $x$. A response to a flip and a response to an overwrite can cost quite different amounts. Also $t$ cannot grow freely in Theorem~\ref{th:source}. For AND on iid bits of mean $.9$ and $t=\lfloor .2n\rfloor$, always predicting zero has worst fixed-query error at most $.9^{n-t}$. Yet with high probability the smallest set of overwrites to one that succeeds identifies all the zeros.

\subsection{A graph test with forbidden transitions}\label{sec:graph}
In a hidden Markov source, unrestricted edits can move outside the language of the generating graph. Then a one-position test can miss a threshold. The following finite test locates the first positive budget without observing the hidden path.

\begin{proposition}[Closed walks]\label{pr:walk}
For a stationary irreducible finite edge-labelled chain with positive edge probabilities choose any vertex $s$. Let $N$ be the submonoid of clean products of closed walks at $s$. Pick a minimal-ideal idempotent $e$ in $N$. Then $R_t>0$ exactly when two equal-length walks $u,v$ from $s$ to $s$ have clean product $e$ and
\[
                 e\phi(qu)e\ne e\phi(qv)e
\]
for a common request of cost at most $t$, evaluating $\phi$ on emissions. The minimum cost is a shortest-path problem on at most $|V|^2|M|^4$ vertices for graph vertex set $V$.
\end{proposition}
\begin{proof}
Take a nonempty closed walk $z$ of product $e$, using a positive power if $N$ is a group. Surround either witness by $z$ on both sides. The alternatives have common length $\ell$, common clean product $e$ and distinct edited products $a_i=ea_ie$, possibly outside $N$. Flag these alternatives in consecutive $\ell$-blocks, exposing the other walks, the initial state and the remainder. Each flag has known endpoints. Factoring path probabilities shows that conditional on these data the flagged choices are independent with weights proportional to the two path probabilities $p_0,p_1$. The expected number of flags is $\lfloor n/\ell\rfloor\pi_s(p_0+p_1)$, with $\pi_s$ stationary mass.

For a flag let $L,R$ be the known exterior products. Choose connectors of products $A,B$ from $s$ to the initial vertex and from the final vertex to $s$. Then $AL,RB\in N$. The global table determines the choice since
\[
 a_i=(eALe)^{-1}\,eA(La_iR)Be\,(eRBe)^{-1},
\]
using inverses in $eNe$. Conditional entropy gives $R_t\ge \pi_s(p_0+p_1)\bent(p_0/(p_0+p_1))/\ell>0$.

Conversely suppose there is no witness. For any closed $u$ at $s$, put $C(u)=e\phi(u)e$. Then $e\phi(qu)e\,C(u)^{-1}$ depends only on the length and request. Indeed, taking a common group exponent $r$, the closed walk $(zuz)^r$ has clean product $e$, and editing only its first inner copy realizes exactly this ratio. Any discrepancy would give a witness.

From the emissions find any compatible walk having $t+1$ disjoint copies of $z$ in each end of length $w\to\infty$, $w=o(n)$. The true walk has this property with probability tending to one. Store the raw ends, endpoint vertices, copy addresses and clean product. For every request choose surviving copies on opposite sides. Between them is a closed walk $u$. Recover $C(u)$ by the connector identity on the clean product, multiply on the left by the precomputed ratio, and apply the outer edits directly. This takes $o(n)$ bits. The encoder can search all paths, so hidden states need never be supplied.

For the test, track two graph vertices and four products, clean and edited on each path, starting at $(s,s)$ and four identities. Advance two edges with one common action of cost zero or one. Accept upon return to $(s,s)$ with both clean products $e$ and distinguishable edited sandwiches.
\end{proof}

\smallhead{A threshold under iid input.}
In the counter of Section~\ref{sec:threshold}, allow only blanks and $a$ in the source, both of positive probability, while still permitting overwrites by $b$. The supported monoid is $\{1,a\}$, with idempotent $a$ in its least ideal. Fewer than $k$ overwrites give an $a$-sandwich determined solely by the request. At $k$ the forced increments read all but $O(k)$ bits. The rate jumps from zero to the full binary source entropy.

\subsection{Exactly what a terminal readout reveals}\label{sec:readout}
Let $f:M\to Y$ be any fixed function and $T_n=(f(\phi(qX_1^n)):|q|\le t)$ the table seen through $f$. Write $p_n$ for its probability mass function. The table of a block may no longer determine how to answer when that block is inserted between other blocks. We show how to recover the distinctions that matter by asking only about the block and short windows at the ends of its two exteriors.

\begin{theorem}[Arbitrary readouts]\label{th:readout}
For every stationary source and fixed $t$, the optimal fixed-length rate for separate requests, and also for simultaneous recovery, is
\[
 \inf\{r:\Pp[-\logb p_n(T_n)>nr]\longrightarrow0\}.
\]
Expected prefix length has rate $\limsup_n H(T_n)/n$. These are multi-letter characterizations. The readout may be a regular label, and action values may lie outside the clean support.
\end{theorem}

\smallhead{Why an average over contexts fails.}
On fair iid bits return the parity if the first bit is one, zero otherwise, with at most one constant overwrite. On the first branch the clean answer and the answer after setting position $i>1$ to zero recover bit $i$. Conditioning on this branch at most doubles each error. Binary Fano therefore forces rate one. On the other branch only the edit of the first bit can unlock parity, so one parity bit suffices. The expected rate is $1/2$. Even in a single ergodic source an average conditional entropy can understate the required fixed length.

\begin{proof}
\smallhead{Moving edits to the ends.}
For a segment $x$ let $P_j(x)$ be the set of products attainable with at most $j$ marks. The tuple $P=(P_0,\ldots,P_t)$ takes values in a finite image monoid $S$ because
\[
                 (AB)_j=\bigcup_{i=0}^j A_iB_{j-i}
\]
implements concatenation. The sets are nested, with $P_0(x)=\{\phi(x)\}$. We claim that except with probability $\delta_w\to0$, uniformly over segment lengths, \emph{every} product at \emph{each} budget is attainable using only marks in the first and last $w$ positions.

Short segments of length at most $2w$ are immediate. On an ergodic component choose a supported word minimizing $|P(x)S|$ and another minimizing $|M\phi(x)|$. These concern different sides of different monoids. With high probability the first $w$ positions contain the first word and the last $w$ contain $t+1$ disjoint copies of the second. Positive frequency, stationarity and averaging over components give uniformity as in Theorem~\ref{th:source}. The whole prefix $U$ of length $w$ has minimum right-ideal cardinality since appending shrinks the ideal and prepending cannot increase its cardinality.

For any realized request choose an untouched copy $K$ of the second word. Write the segment $UVW$ with $V$ ending at that copy and let $u=\phi(U)$, $v=\phi(V)$. The inclusion $P(UV)S\subseteq P(U)S$ is equality by minimality. Thus there is $D\in S$ with
\[
          P(UV)D=P(U),\qquad D_0=\{r\},\qquad uvr=u.
\]
If $g$ is the edited product of $UV$ with $j$ marks, then $g\in M\phi(K)=Muv$, by the untouched copy and left-ideal minimality for the clean segment. Hence $g=cuv$ for some $c$, giving $grv=g$. Also $gr\in P_j(U)$ by the tuple equation. Realize $gr$ on $U$, leave $V$ clean and keep the edits in $W$. This proves the claim, including for edits that generate unsupported products.

\smallhead{A fixed list of probes.}
Divide into blocks of length $b\ge2w$ and send the final remainder raw. Send each block's tuple $P$, raw ends of width $w$ and the clean product of the unexposed middle. By multiplying tuples we know the attainable product sets on each exterior of each block. By enumerating marks at the two ends of each exterior we can test whether all these sets have localized witnesses. The middle products let us do this even without cancellation. Short overlapping windows are completely exposed. The expected fraction of blocks failing either test is at most $2\delta_w$. Send these blocks raw.

For a good block and local request of $j$ marks, identify two members $m,m'$ of its $P_j$ precisely when
\[
         f(LmR)=f(Lm'R)
\]
for all exterior products $L,R$ attainable with combined budget at most $t-j$. Recover the class of the true product by querying the given global decoder on the local marks together with each such pair of localized witnesses. Use a fixed default if a response vector is infeasible. For a fixed block all possible calls, across all local requests and data-dependent witness choices, lie in the fixed set of $Q_{b+4w}$ requests supported on the block and the four exterior windows, or fewer. Thus the probability of a wrong class on a good block is at most $Q_{b+4w}\eps_n$ \emph{without conditioning on goodness}.

\smallhead{From separate errors to an exact table.}
Share the decoder coins in advance. The encoder can compare every class with the truth and append the raw block upon any discrepancy. One indicator per block and all auxiliary fields have expected length per symbol
\[
 O\big((1+w)/b+b/n+\delta_w+Q_{b+4w}\eps_n\big)=o(1)
\]
by taking $w\to\infty$, $w/b\to0$ and $b\to\infty$ sufficiently slowly. For a joint request choose a representative of each recovered class inside that block's $P_j$. Replace true products one block at a time. At every replacement the other representatives are still attainable with their allocated budgets, so the defining equality preserves the readout. Raw blocks use true products.

This gives exact reconstruction with $o(n)$ additional expected bits. For fixed length truncate these extra bits at a deterministic $o(n)$ threshold exceeding their mean by a diverging factor. Markov's inequality gives vanishing overflow. The remaining coding step is standard information spectrum theory~\cite{spect}. At fixed coins an $s$-bit code recovers at most $2^s$ table values, so its success probability on tables of mass below $2^{-s-\lambda}$ is at most $2^{-\lambda}$. Conversely the tables of mass at least $2^{-s}$ fit in $s$ bits. For expected length use the entropy lower bound conditional on independent coins and the Shannon prefix code. The auxiliary fields were self-delimiting given the block sizes and indicators.
\end{proof}

\subsection{A fixed error allowance for edits in a bounded interval}\label{sec:lossy}
Here both $t$ and $g\ge1$ are fixed. Allow the empty request and all requests with at most $t$ marked positions whose first and last marks are at distance at most $g-1$. The interval itself is chosen after encoding. This includes \emph{all} single edits.

Let $P_b$ be the resulting length-$b$ profile of a stationary ergodic source. A reproduction $Y$ is any answer table, possibly inconsistent with every word. Require the clean answer and every request touching the first or last $g-1$ positions to be exact almost surely. For every other fixed request $q$ require $\Pp(Y_q\ne (P_b)_q)\le D$. Define
\[
       \Gamma_b(D)=\min_{Y\mid P_b} I(P_b;Y)
\]
over these constraints. This is a finite convex optimization in the channel. The edge convention is internal to the computation.

\begin{theorem}[Local edits at fixed error]\label{th:lossy}
With $\limsup_n\max_q\Pp(\text{error on }q)\le D$, $0\le D\le1$, the operational rate is
\[
             R(D)=\lim_{b\to\infty}\frac{\Gamma_b(D)}b
                    =\inf_b\frac{\Gamma_b(D)}b .
\]
For stationary irreducible finite hidden Markov inputs $0\le\Gamma_b(D)-bR(D)\le C$ with $C$ independent of $b$ and $D$. At zero allowance, $R(0)$ is the profile entropy rate even without full support.
\end{theorem}

\begin{proof}
\smallhead{Why cuts are inexpensive.}
At most a constant number of requests per cut need protection. A query with marks on both sides restricts to protected requests on both pieces. One confined to a piece uses its answer and the exact clean answer of the other. Protected requests in the combined word stay exact. Generate the two reproductions independently conditional on their own profiles and compose their answers. This defines a joint law with the combined profile, hence an admissible channel from it by conditioning. Data processing and entropy subadditivity give
\[
  \Gamma_{b+c}(D)\le I(P_b,P'_c;Y_b,Y'_c)
  \le I(P_b;Y_b)+I(P'_c;Y'_c),
\]
where the prime denotes the second piece. The source pieces need not be independent. This gives the limit.

Given an operational message, sample answers for every request, also sending clean and protected answers in $O(1)$ bits. The information about the profile in this table is at most the message length plus $O(1)$, since the coins are independent of the input. At $D>0$ mix a channel of error $D+o(1)$ with exact reproduction at probability $o(1)$ if necessary. This costs $o(n)$ additional information. At $D=0$ there are only $O(n)$ requests. Fano's inequality and subadditivity bound the conditional entropy of the profile given the table by $o(n)$. This proves necessity. Here zero allowance means vanishing error, which need not equal exact coding on every supported input.

\smallhead{An achievability detail for individual requests.}
Fix $b$ and an optimal channel $W$. We use a type covering argument as in empirical coordination~\cite{coord}, with two extra precautions. A single phase of nonoverlapping blocks may fail to give the stationary law. And a good average response does not ensure a good response at a specified address.

Partition the word into chunks of length $\lfloor\sqrt n\rfloor$ and a final short remainder. In each complete chunk choose an independent uniform public phase modulo $b$, keeping all whole $b$-blocks in that phase. Keep all remaining letters raw for $o(n)$ bits. The empirical distribution $p$ of the $m$ block profiles converges in probability to the law of $P_b$. Indeed conditional on the word, the expected counts are the sliding counts within chunks divided by $b$. Chunk boundaries discard a vanishing fraction of windows. The ergodic theorem gives the limit of the sliding frequencies. The conditional variance of each normalized count tends to zero by independence of phases and the bound $O_b(\sqrt n)$ on the count in one chunk.

For each input type $p$ near that law, round each row of $W$ on its actual multiplicity to form a conditional type $W_m$, keeping zero entries zero. All positive-probability input symbols then have multiplicity growing uniformly, so the largest row discrepancy tends to zero. Null symbols never occur. Transmit the type in $O_b(\log n)$ bits. In a public codebook for this type draw reproduction strings independently and uniformly from the type class of $pW_m$. For any fixed input string of that type, a draw has the desired joint type with probability at least
\[
                   (m+1)^{-C_b}\,2^{-m I(p,W_m)}
\]
by the multinomial bounds on type classes. Send the index of the first success. At rate $I(P_b;Y)+\xi$ per block for any fixed $\xi>0$, continuity gives vanishing failure probability by choosing the type neighborhood small enough. Atypical types and failures use a special message.

Conditional on success the selected reproduction is uniform over the compatible strings. Each individual occurrence of a given input symbol therefore has marginal equal to its rounded row. The decoder needs only the publicly indexed reproduction. For a fixed global request, crossing blocks are exact, including cuts involving raw leftovers. Otherwise at most one nontrivial local answer is used. For a fixed choice of phases, the \emph{unconditioned} law of that block is stationary. Its expected row error is at most $D$. Restriction to good types can only decrease the unnormalized expectation of this nonnegative error. Add the uniform rounding error and probability of exceptional events, and average over the phases. This bounds the maximum over fixed requests by $D+o(1)$. Take $\xi$ to zero.

\smallhead{Finite approximation.}
Use an optimal reproduction on $mb$ letters of the hidden Markov source of Theorem~\ref{th:source}. Provide the two consumed end strings and other auxiliary fields from that theorem. Also expose every local answer touching a consumed string or a protected edge. Each position occurs in $O_{g,t,\Act}(1)$ such requests, so expected auxiliary cost is at most $mC'$ uniformly in $D$. Every remaining request lies inside the protected sandwich. Apply the multipliers to \emph{that same fixed global entry}, returning an arbitrary value on an invalid inversion. The local error event is contained in the error event for that entry. Choosing a data-dependent subrequest among fallible answers here could lose the bound $D$. Let $Y_i$ denote the resulting local table and $P_i$ its target. Each marginal gives an admissible channel. Since total correlation is at most $(m-1)J$ by the hidden-state cut argument,
\[
 m\Gamma_b(D)\le\sum_i I(P_i;Y_i)
 \le I(P_1,\ldots,P_m;Y_1,\ldots,Y_m)+(m-1)J
 \le\Gamma_{mb}(D)+mC'+(m-1)J.
\]
The global reproduction depends on the word only through its profile, which the local profiles determine. Let $m$ grow.
\end{proof}

\subsection{Separated overwrites and the parity curve}\label{sec:parity}
Two distant marks can require two fallible local answers. A single-block allowance of $D$ no longer controls the combined error. In an XOR problem there is a sharp correction, even allowing a completely global encoder. The fixed-arity parity law and a more general iid finite-product approach appear in the companion manuscript~\cite{ordered}. We give a direct proof for the regular label of our experiments to make clear why independence of the decoder's errors need never be assumed.

\begin{proposition}[Parity with locally protected cues]\label{pr:xor}
On fair iid bits let $E$ be the XOR of the bit after the first $00$ and the bit before the last $11$, with missing components zero. For parity alone or $H=E\oplus\mathrm{parity}$, fixed $t\ge1$ and $0<D<1/2$, the rate at maximum fixed-request error $D$ for at most $t$ constant overwrites is
\[
 R_t^H(D)=1-\bent(d),\qquad d=\frac{1-(1-2D)^{1/t}}{2}.
\]
The same rate holds if distinct marks must be separated by at least any prescribed $o(n)$ gap.
\end{proposition}
\begin{proof}
Send the clean parity and raw ends of diverging sublinear width. Except with vanishing probability these ends contain $t+1$ disjoint triples starting in $00$ on the left and ending in $11$ on the right. Thus the edited cues are known simultaneously. Corrections to parity amount to XOR of the original addressed bits and known replacement bits. Conversely any code for $H$, augmented by those same fields, answers the parity of any allowed $t$ bits by setting them to zero.

\smallhead{Achievability.}
Cover the cube with Hamming balls of radius $\lfloor nd\rfloor$. Their volume $V$ permits a cover of size $\lceil(n+1)2^n/V\rceil$ by independent uniform sampling and the union bound. Send a center after a public random translation and permutation, using $n(1-\bent(d))+o(n)$ bits as in the covering construction of~\cite{dor}. Undo both operations. Since the translated permuted word is uniform independently of the permutation, the error set at a given weight $k\le nd$ is a uniform $k$-set. For $j\le t$ fixed positions the parity error is
$(1-(1-2k/n)^j)/2+O_t(1/n)\le D+o(1)$
by coupling sampling with and without replacement.

\smallhead{Converse by conditioning a few coordinates.}
Write the input as fair signs $X_i$ and condition on all independent coins and the $s$-bit message. Let $Z_l$ also include $l$ independent uniform indices and their signs. For a fresh uniform index $I$ write $a_l=H(X_I\mid I,Z_l)$. This sequence decreases from at most one. For $t$ fresh iid indices, the expected conditional total correlation of their signs given the indices and $Z_l$ is
$\sum_{j=0}^{t-1}(a_l-a_{l+j})$ by the chain rule. Averaging over $0\le l<m$ bounds this by $t^2/m$. Fix a minimizing $l$ with $m=\lfloor\sqrt n\rfloor$. This is the correlation rounding idea of~\cite{round}. Pinsker's inequality and Jensen imply that replacing the tuple's posterior by the product of its marginals changes optimal expected sign bias by $o(1)$. Repetitions and pairs within the excluded gap have probability $o(1)$.

Conditional on $Z_l$ the word is uniform on a cell because all coins have been fixed. For fixed coins and revealed indices there are at most $2^{s+l}$ cells. Except on probability $2^{-\sqrt n}$ the realized cell has size at least $2^{n-s-l-\sqrt n}$. With $B=n^{-1}\sum_i|\E[X_i\mid Z_l]|$, entropy subadditivity in each such cell and concavity give
\[
                 1-s/n-o(1)\le \bent((1-B)/2).
\]
Under the product posteriors the mean optimal parity bias over iid indices is $B^t$. Revealing the extra coordinates can only help, so $1-2D\le \E B^t+o(1)$. The cell bound forces $\liminf s/n\ge1-\bent(d)$. This also proves the converse for separated addresses.
\end{proof}

\smallhead{Where the convolution law stops.}
Taking $t$ large \emph{after} the blocklength limit gives $1-R_t^H(D)=\Theta_D((\log t)/t)$. The formula does not extend to all regular parities. For the overlap statistic in Section~\ref{sec:windows} store the clean statistic and both $r$-bit endpoints. Correct the endpoints exactly and leave the statistic unchanged. At most $t(r+1)$ windows are hit, and each can change only if all unmarked letters in it are one. Thus the maximum error is at most $t(r+1)2^{-(r+1-t)}$ for $t\le r+1$. At $r=12,t=2$ this is $26/2048<.013$, giving zero rate at $D=.1$ even for unrestricted addresses.

\section{A learning criterion}\label{sec:learning}
For a finite-valued function $F$ under uniform binary inputs define the total influence
\[
 I(F)=\sum_{i=1}^n\Pp\{F(X)\ne F(X^{\oplus i})\},
\]
where $\oplus i$ flips a bit. A forced overwrite, in contrast, can leave a word unchanged. This distinction gives a bound for arbitrary functions.

\begin{lemma}\label{lem:infl}
Suppose an $s$-bit message predicts $F(X)$ after forcing a uniformly random coordinate to zero with average error $\eps$. For $\eps\le I(F)/(2n)$,
\[
 s+\logb|\operatorname{range} F|
 \ge n\left[1-\bent\left(\tfrac12-I(F)/(2n)+\eps\right)\right].
\]
If both forced values are available, each at average error at most $\eps\le 1/4$, then
\[
 s+\logb|\operatorname{range} F|\ge I(F)-2n\eps-n\bent(2\eps).
\]
\end{lemma}
\begin{proof}
Give the clean label to the decoder. Guess that the original bit was one exactly if the answer differs from the label. With an exact answer this is correct on zeros and on sensitive ones. Sensitivity is independent of that bit. The success probability is at least $1/2+I(F)/(2n)-\eps$. Binary Fano, entropy concavity and independence of the input bits give the first bound, conditioning on any public coins.

With two answers, include independent decoder seeds among the public coins. Let $E$ denote at least one error for the queried coordinate. When $E$ is false and the answers differ, the clean label determines the bit. In the conditional entropy of that bit given message, label, coins and index, first describe $E$ at cost at most $\bent(2\eps)$, then allow one bit on error or insensitivity. The resulting bound is $\bent(2\eps)+2\eps+1-I(F)/n$. Sum individual entropy bounds as before.
\end{proof}

A threshold predictor is an arbitrary decoder of tests $\operatorname{sgn}p_\ell(x)$ with $\operatorname{sgn}(0)=+1$ and real polynomials of degrees $d_\ell$. We charge $\sum_\ell d_\ell$, since arbitrarily many degree-one tests can reveal the input.

\begin{theorem}[Passive learning and approximation]\label{th:learn}
For the full product with overwrites on uniform binary inputs exactly one alternative holds.
\begin{enumerate}
\item If $R_1=0$, total influence is bounded. For every $0<\eta<1$ and fixed $t$, a learner using an $n$-independent number of iid examples labeled only by the unedited product can, with confidence $1-\eta$, correctly answer \emph{all} requests of at most $t$ overwrites on a fresh word with probability at least $1-\eta$. It retains $O_M(t+\log(1/\eta)+1)$ bits per test word. The ordinary product admits error $\eta$ with this many degree-one tests and a decoder.
\item If $R_1>0$, some $\eta_0,c>0$ work for every sufficiently large $n$. Total influence is at least $cn$. Even given the model, error at most $\eta_0$ for one uniformly random position forced to zero requires at least $cn$ retained bits. Any threshold predictor of the \emph{unedited} product with error at most $\eta_0$ satisfies $\sum_\ell d_\ell\ge c\sqrt n$.
\end{enumerate}
Training and testing lengths agree. The passive sample bound concerns learning with the indicated retention guarantee.
\end{theorem}

\smallhead{Proof idea.}
If a protected middle depends only on its length, passive labels can fill a table indexed by the two ends. In the other case one local change survives in every exterior. Repeating the witness forces linear total influence. The same sensitive pairs then constrain both retained information and threshold degree.

\begin{proof}
In the first case $C(w)$ depends only on length. Choose boundary width $a$ with $t+1$ disjoint copies of $z$ at both ends except with probability $\eta$. Nonoverlapping aligned trials and a binomial tail bound give $a=O_z(t+\log(1/\eta)+1)$. If $n<2a$, keep the whole word. Otherwise after any edits an intact copy on each side still encloses a group element determined only by the intervening length. Thus every word with those edited boundary letters has the same product. For coordinate $i$ to be sensitive, a copy must be absent on its left or on its right. The two failure probabilities have geometric tails in the respective distances to the ends. Summing gives $O_z(1)$.

For each of the $D=2^{\min(n,2a)}$ boundary patterns store the label of the first training example with that pattern. With $D(\ln D+\ln(1/\eta))$ examples rounded up, all patterns are seen except with probability at most $\eta$. On this event the table works simultaneously for all edits of a good test word. Its inputs are at most $2a$ individual coordinates. The table size can be exponential in $t$. Knowing a suitable width bound suffices. The transitions and the particular word $z$ need not be given to the learner.

In the second case choose equal-length $u,v$ differing at only one bit with $C(u)\ne C(v)$. They exist by walking between words with different $C$ values one bit at a time. On any occurrence of $zuz$ the flip to $zvz$ changes the product regardless of exterior letters by~\eqref{eq:cancel}. Using disjoint blocks of length $b=2|z|+|u|$ gives $I(F)\ge 2^{-b}\lfloor n/b\rfloor$. Lemma~\ref{lem:infl} gives the storage bound.

A predictor $\widehat F$ of error $\eta$ satisfies $I(\widehat F)\ge I(F)-2n\eta$ since both ends of a random cube edge have the uniform law. A changed decoder output requires at least one changed test. The sensitivity theorem of OpenAI~\cite[Theorem 1]{gl}, after multilinearization and recoding bits as signs, gives
\[
 I(F)-2n\eta\le I(\widehat F)\le 8\sqrt n\sum_\ell d_\ell.
\]
Choose $\eta_0$ sufficiently small for both arguments. The quantitative threshold bound uses the cited theorem. The storage bound is independent of it.
\end{proof}

\smallhead{Sharpness and dependence on length.}
For parity, take a polynomial of the Hamming weight with one root between each pair of consecutive integer weights in a central interval of width $O_\eta(\sqrt n)$, with overall sign chosen to agree at the first weight. A binomial tail bound gives error at most $\eta$ for fixed $\eta>0$. Thus the universal order $\sqrt n$ in the second alternative is sharp. Older sublinear sensitivity estimates at every fixed degree would suffice for the qualitative exclusion of bounded total degree.

The simultaneous correctness condition is closely related to the exact-in-the-ball criterion in robust learning. Exponential sample costs for conjunctions are known~\cite{robust}. Here is the obstruction in our notation. Use the two-element AND monoid and two possible teachers, one sending both letters to zero and one sending each to itself. Both have zero rate. At $n=2t>0$ the clean labels differ only on the all-one word. Yet at least half the test words can reach that word by $t$ overwrites. Couple the training inputs and learner coins. When the all-one training word is absent, the learned rule is identical. Its two simultaneous error probabilities sum to at least $1/2$, since on each reachable word there is an incompatible request. For $\eta<1/4$, confidence $1-\eta$ for both teachers requires $(1-2^{-2t})^m\le 2\eta$ for $m$ training words. Even unlimited message length cannot remove this obstruction.

\begin{proposition}[Long words remove the exponential sample cost]\label{pr:long}
Consider a known fixed finite family of possible zero-rate binary product teachers with a common finite label space, under uniform bits. There is a family constant $A$ such that for $0<\eta,\delta<1/2$ and $n\ge A(t+\log(1/\eta)+1)$, $O_{\rm family}(1+\log(1/\delta))$ passive labels at length $n$ suffice. With confidence $1-\delta$ all edits on a fresh word are answered correctly with probability at least $1-\eta$. The word costs $O_{\rm family}(t+\log(1/\eta)+1)$ bits.
\end{proposition}
\begin{proof}
Concatenate one guard word per teacher to form $Z$. On $xZuZy$ all labels depend only on the tuple of products of $x$, that of $y$, and $|u|$, by the easy case of Theorem~\ref{th:learn}. For middle lengths at least some $N$ the length dependence has a common period $L$, since we can replace $u$ by $0^{|u|}$ and powers in a finite monoid are eventually periodic.

If two teachers disagree anywhere on such a word with $|u|\ge N$, shorten $x$ and $y$ separately, preserving their product tuples and lengths modulo $L$. Removing loops in the tuple automaton crossed with the residue counter leaves each length at most $D=L\prod_\nu |M_\nu|$, where $\nu$ indexes teachers. Enlarge the middle to keep total length fixed. On imposing just those two shortened ends including $Z$, disagreement persists across \emph{every} middle. Thus the probability of clean disagreement is at least $\alpha=2^{-2(D+|Z|)}$, independently of $n,t$.

For family size $J$, fit any consistent teacher from $\lceil\ln(J/\delta)/\alpha\rceil$ examples. Except with probability $\delta$, it agrees with the truth on all the above words of length $n$. Take two ends wide enough for $t+1$ disjoint copies of $Z$ in each with joint failure probability at most $\eta$, leaving $N$ or more letters between the ends. This is possible by the stated length condition. After any edits, use surviving copies and fill the unknown interior arbitrarily. Every completion gives the same correct answer.
\end{proof}

\subsection{A binary regular label and the effect of length}\label{sec:scalar}
A regular language supplies a label $f(w)$ read from $\phi(w)$. The dichotomy extends separately to each residue modulo $h=|z|$. Call a residue hard if it contains the length of some pair
\[
       xzuz y,\quad xzvz y,\qquad f(xzuz y)\ne f(xzvz y),
\]
where $u,v$ differ at one bit. This finite test can track two products, the phase of the displayed pattern, the length residue and the one difference. In any residue lacking such a witness, the label between any two intact copies of $z$ is independent of the middle by single-bit changes. The proof of the easy alternative applies unchanged.

For a hard residue let the witness length be $n_0$. For $n=n_0+mh$ and each $j=0,\ldots,m$, consider
\[
             x z A u B z y,\qquad |A|=jh,\quad |B|=(m-j)h .
\]
The events $e\phi(A)=e$ and $\phi(B)e=e$ have probabilities bounded below independently of these lengths. For the first, consider the walk from $e$ multiplying on the right in $h$-letter chunks. From any reachable $e\phi(a)$ a return word is $z(az)^{r-1}$ where $r$ is an exponent of $G$. Its length is a multiple of $h$. Choose one return per reachable state and pad to a common chunk count by copies of $z$. From the state before the final such chunks, that return has fixed positive probability. Shorter walks can use only copies of $z$. On the other side prepend $(za)^{r-1}z$ and use reversed chunk order. These events involve disjoint bits. Together with the fixed letters they give a positive lower bound for sensitivity at the indicated bit for each $j$. These positions are distinct, so influence is linear on the residue. Lemma~\ref{lem:infl} and the degree argument apply directly.

For the syntactic monoid, distinct products are distinguished by some left and right context. Thus a hard product yields at least one hard label residue. Acceptance on even-length words of odd Hamming weight has zero sensitivity at odd lengths and sensitivity $n$ at even lengths.

\smallhead{Precedents.}
Sin'ya and Yuyama~\cite[Theorem 17]{siny} characterize approximation by generalized definite languages through trivial groups in the minimal ideal. Berth\'e, Goulet-Ouellet and Perrin~\cite[Theorem 3.6]{berge} give a related prefix and suffix description under shift-invariant measures. Here length is public. For instance, parity of length has a nontrivial group and zero overwrite rate. The endpoint construction above protects every bounded edit of a good test word.

\section{A single system with many different source rates}\label{sec:windows}

For $r\ge1$ store the first and last at most $r$ bits of $w$, and a bit $B(w)$ giving the parity of the number of overlapping all-one windows of length $r+1$. The product of summaries truncates the endpoints and adds the two parities and the parity on the left suffix followed by the right prefix, modulo two. This last term counts precisely the crossing windows. The product is associative since it computes the summary of concatenation. There are $2^r-1+2^{2r+1}$ summaries. Short words contribute the first term. Any two full endpoints and either parity are possible by inserting zeros and, if needed, an isolated run. The statistic at $r=1$ is the familiar count behind the Rudin--Shapiro sequence.

\begin{proposition}\label{pr:windows}
For iid bits with $\Pp(X_i=1)=p\in(0,1)$ and both overwrites,
\[
 0=R_0<R_1<\cdots<R_r=\bent(p).
\]
In particular a single edit decides positivity but need not determine the entire rate.
\end{proposition}

\begin{proof}
Let $S$ be nonempty, and $a$ assign a bit at each of its sites. In arithmetic modulo two define the mixed difference
\[
 \Delta_S(a)=\bigoplus_{T\subseteq S} B(x[T\gets a])
   =\left(\prod_{j\in S}(x_j\oplus a_j)\right)D_S,\qquad
 D_S=\bigoplus_{W\supseteq S}\prod_{j\in W\setminus S}x_j ,
\]
where $W$ ranges over the windows. Each term missing a site of $S$ cancels in pairs. Thus we know $D_S$ from all assignments, and also $x_S$ whenever $D_S=1$. Conversely these data for $|S|\le t$ and the clean summary determine the profile since summation over subsets in this arithmetic is self-inverse.

For $r\ge2$ make any interior site $i$ strictly internal to a window and take $S$ to be the other $r$ sites. As $S$ includes both ends, $D_S=x_i$. The endpoints are stored. For $r=1$ the corresponding values are $x_{i-1}\oplus x_{i+1}$ with outside bits zero, allowing successive recovery starting from $x_1$.

For each $1\le t\le r$, in disjoint blocks of length $2r+2$ hide the center $x$ of each occurrence at the prescribed block alignment of
\[
             0^r\,x\,1^{r-t}\,0^{t+1}.
\]
Reveal which blocks qualify and all other data. Every window containing $x$ contains at least $t$ other zeros. Thus the profile for $t-1$ edits is fixed by the disclosure. Setting the first $t$ zeros after the short run to ones gives exactly $x$ as the change in parity, since the $r$ ones immediately following $x$ are followed by a zero. Conditional independence of hidden centers and nesting of profiles give
\[
 R_t-R_{t-1}\ge (1-p)^{r+t+1}p^{r-t}\bent(p)/(2r+2).
\]
\end{proof}

\smallhead{Computing the rate.}
Only sets $S$ of span at most $r$ can contribute. Record at $i$ all the signals $(D_S,x_S\text{ if active})$ with $\min S=i$ and $|S|\le t$. This is a function $O_i$ of the $2r+1$ bits centered at $i$. On finite words use zero padding and omit sets extending beyond the word. On a two-sided stationary process only $2r$ boundary signals differ, costing $O_{r,t}(1)$ bits together with the clean summary. Thus $R_t$ is the entropy rate of $O$.

For a stationary first-order Markov source, put $Z_0=X_{1-r:r}$ and use the classical entropy bounds for functions of Markov chains~\cite{birch},
\[
 L_m=H(O_m\mid O_1^{m-1},Z_0)\le R_t\le
 H(O_m\mid O_1^{m-1})=U_m.
\]
Indeed conditioning on the hidden state screens off the earlier past. The gaps sum through $m$ to $I(Z_0;O_1^m)\le 2r$. The code merges proportional hidden-state weight vectors using exact integer ratios. It bounds logarithms by a convergent series with an explicit remainder and rounds endpoints outward. Computation limits apply only between completed depths. Table~\ref{tab:rates} gives enclosures. These are deterministic bounds, not sampling confidence intervals.

\begin{table}[t]
\centering
\caption{Required bits per letter for the 135-element product ($r=3$). The middle two rows change the iid bias. The last two rows are symmetric stationary chains with the indicated switch probability.}\label{tab:rates}
\small\medskip
\begin{tabular}{@{}lccc@{}}\toprule
Source&Source rate&One overwrite&Two overwrites\\\midrule
Fair iid&1&$[.609224,.609340]$&$[.97988751,.97988753]$\\
iid, $.2$ ones&.721928&$[.126696,.126699]$&$[.505948,.505949]$\\
iid, $.8$ ones&.721928&$[.676354,.689534]$&$[.72186656,.72186658]$\\
Switch $.2$&.721928&$[.551933,.556946]$&$[.67567908,.67567910]$\\
Switch $.8$&.721928&$[.399194,.399425]$&$[.721553,.721649]$\\\bottomrule
\end{tabular}
\end{table}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=9.5cm,y=0.72cm,font=\small]
\foreach \x/\value in {0/0,.2/.2,.4/.4,.6/.6,.8/.8,1/1}{
  \draw[graytext!23,line width=.4pt] (\x,-.44)--(\x,3.2);
  \node[below,text=graytext,font=\footnotesize] at (\x,-.44) {\value};
}
\draw[graytext!45] (0,-.44)--(1,-.44);
\node[anchor=east,text=navy] at (-.035,2.58){One overwrite};
\node[anchor=east,text=navy] at (-.035,.58){Two overwrites};
\foreach \y/\p/\a/\val in {2.93/.2/.7680/76.8,2.23/.8/.5531/55.3,.93/.2/.93594/93.6,.23/.8/.99955/99.95}{
  \ifdim \p pt < .4pt\def\hue{pine}\else\def\hue{clay}\fi
  \fill[\hue] (0,\y-.225) rectangle (\a,\y+.225);
  \node[anchor=east,text=white,font=\footnotesize] at (\a,\y){\val\%};
}
\node[anchor=west,text=pine,font=\footnotesize\bfseries] at (0,3.82){Switch probability .2};
\node[anchor=west,text=clay,font=\footnotesize\bfseries] at (.54,3.82){Switch probability .8};
\end{tikzpicture}
\caption{Fraction of source entropy needed for retrospective answers. Both chains have fair marginals and entropy rate $.721928\ldots$. The more persistent source costs more at one overwrite and less at two. Bars show approximate midpoints of the rigorous intervals in Table~\ref{tab:rates}.}\label{fig:cross}
\end{figure}

The ranking reversal in Figure~\ref{fig:cross} rules out predicting the cost from the source entropy rate and the one-letter distribution alone. Finite-block extrapolation can also mislead. For fair bits, $H(\prof_1(X_1^{24}))/24$ is $.723900$ to six decimals. Conditioning to depth 22 in the stationary calculation already gives the much lower interval in the table.

\section{Worst-case storage and the first expensive edit}\label{sec:worst}
Define $B_e(l)$ for an idempotent $e$ to be the number of distinct tables
\[
          \big(e\phi(qw)e: |q|\le t\big),\qquad
          w\in\Alphab^l,\quad\phi(w)=e.
\]
All idempotents now matter, including those outside the minimal ideal.
\begin{theorem}[Exact rate and dichotomy]\label{th:worst}
For fixed $t$, the optimal worst-case rate with vanishing error per request is
\begin{equation}\label{eq:h}
 h_t=\lim_{n\to\infty}\frac{\logb N_t(n)}n
 =\sup_{l\ge1,\ e^2=e,\ B_e(l)>0}\frac{\logb B_e(l)}l .
\end{equation}
Exact one-pass encoding attains this rate. If some $B_e(l)\ge2$, even fixed error below $1/2$ requires $\Omega(n)$ bits. Otherwise there is an exact $O(\log(n+2))$-bit summary supporting append, concatenation and a sparse request in a constant number of word operations, with constants depending on the system and $t$.
\end{theorem}

\smallhead{Proof idea.}
Typical inputs force the least ideal to appear. In the worst case a word can stay inside a smaller part of the machine indefinitely. We detect such words by counting loops among canonical representatives, then surround a variable loop by repeated idempotent guards. That makes each block recoverable with a fixed number of probes.

\begin{proof}
Submultiplicativity of $N_t$ gives the limit. Distinct answers imply an exact storage minimum of $\lceil\logb N_t(n)\rceil$ at a fixed length. A one-pass block code reads length-$b$ blocks, saving an index per profile in $\lceil\logb N_t(b)\rceil$ bits. Keep a final short block raw. To answer a request decode and multiply local answers in order. Take $b$ large. One may let $b\to\infty$ slowly and compute ranks by enumeration with $o(n)$ extra space, without a useful time guarantee.

\smallhead{The local lower bound.}
Choose one representative for each of the $B=B_e(l)$ tables. Concatenate $m=\lfloor n/l\rfloor$ independent choices. From a global query confined to one block, multiply the answer on both sides by $e$. This gives the corresponding table entry even at the endpoints. Thus $N_t(ml)\ge B^m$. To reach an arbitrary length, append a prefix of a fixed length-$l$ word of product $e$, then multiply the received answer by the known complementary suffix product before applying this argument.

For uniform choices an encoder permits recovery of any one block index with at most $\binom B2$ predetermined separating requests, a number fixed as $n$ grows. A union bound and Fano give at least $m(\logb B-o(1))$ bits, using conditional entropy subadditivity over the independent choices. For two choices and error $\eps<1/2$ one gets $m(1-\bent(\eps))$ bits from a single test per block. These are ordinary random access bounds~\cite{nayak}.

\smallhead{Canonical histories.}
Pairs of equal-length words with different profiles form a synchronously regular relation. An automaton reads both letters at once, guesses a common action at each step, counts nondefaults up to $t$ and compares products at the end. Complement for equality, intersect with lexicographic comparison and project away the smaller word. Complement again. This gives the regular language $R$ of lexicographically least representatives. It has exactly $N_t(n)$ words at length $n$. These closure operations and regular-language growth are classical~\cite{mono,growth}. A factor of a least representative is itself least, since an equivalent smaller factor could replace it.

Consider a trimmed deterministic automaton for $R$, counting parallel edges with different letters. If $\rho$ is the largest spectral radius of a strongly connected component, then $h_t=\logb\rho$. Indeed ordinary path counting gives an upper bound polynomial times $\rho^n$. In a maximizing component, at one state the number of length-$m$ loops is at least $c\rho^m$ along arbitrarily large multiples of its period by Perron--Frobenius. Fixed access and exit paths turn these loops into distinct accepted words. As every length occurs, $\rho\ge1$.

\smallhead{Making the entropy local.}
Thin the loops to at least $c\rho^m/|M|$ with one common product $a$, constant on an infinite subsequence. Choose fixed $r$ such that $a^r=e=e^2$. Concatenate $r$ independently chosen retained loops, obtaining at least $(c\rho^m/|M|)^r$ candidate loops $x$ of product $e$. Repeating just one chosen loop would lose rate. Fix one earlier nonempty loop $g$ of product $e$, of length independent of $m$. Use blocks
\[
                     w_x=g^{t+1}\,x\,g^{t+1}.
\]
In the fixed accepting context these give distinct canonical words. A separating request for any pair leaves an intact $g$ on each side. Between these two intact copies, the edited middle products $T_x,T_y$ satisfy $eT_x e\ne eT_y e$, since the exterior is shared. Erase the marks outside the intact copies, retaining all inner marks, including any on other guard copies. The two sandwiched block answers are now exactly $eT_x e,eT_y e$. Thus
\[
 B_e(rm+2(t+1)|g|)\ \ge\ (c\rho^m/|M|)^r .
\]
This proves the converse inequality in~\eqref{eq:h}. The use of loops for random access has close precedents in sliding-window lower bounds~\cite{slide}. Intact guards are needed here to transfer the whole rate without an assumption of cancellation.

\smallhead{Implementation at zero rate.}
If $\rho=1$, each cyclic component is a simple cycle, since two internally distinct outgoing choices in one component would give exponential growth by equalizing return lengths. Hence accepted paths have finitely many forms
\[
             u_0 v_1^{m_1} u_1\cdots v_d^{m_d}u_d,
\]
with fixed words, nonempty $v_i$ and nonnegative counts. Store the path form and counts, using $O(\log(n+2))$ bits. A sparse query splits only constantly many powers. Finite monoid powers are eventually periodic, so it costs constantly many operations on words with $O(\log(n+2))$ bits, allowing division by fixed constants.

For concatenation, apply the synchronous finite automaton recognizing profile equality with a canonical second tape. The first tape has a bounded expression from the two given path forms. Enumerate the finitely many second-tape forms, relative orders of segment boundaries and automaton states at these cuts. Each overlap is a pair of periodic strings with fixed starting phases, which can also be enumerated. For fixed endpoint states the permissible overlap lengths are ultimately periodic by iterating the finite control with the phases. Split these into fixed lengths or residue classes with lower bounds. Include fixed literal lengths and require each power segment to have length divisible by its period. Guess all cut residues modulo one common period. The remaining conditions on scaled integer cut positions are difference inequalities with fixed input cuts relative to the origin. Feasibility and a solution follow by shortest paths in a constant-size graph with integral weights. At least one case succeeds and every success spells the same representative. An append is a concatenation with a singleton. The constants can be prohibitive, and arbitrary splitting of a compressed summary is not implied.
\end{proof}

\smallhead{A decision algorithm without constructing the representative automaton.}
Read two letters and one common action on each edge. Track four products for the original and edited strings, starting at $(1,1,1,1)$. Give an edge cost zero for the default and one otherwise. Stop at $(e,e,a,b)$ with $e^2=e$ and $eae\ne ebe$. The shortest path cost is the first budget with positive rate, or infinity if unreachable, by Theorem~\ref{th:worst}. This uses at most $|M|^4$ vertices. The multiplication table can itself be exponentially larger than the original recurrent state description.

\subsection{The transition can occur at any budget}\label{sec:threshold}
Fix $k\ge2$ and use states $0,\ldots,k,\dagger$. Letter $b$ increments the counter, sending $k$ to the sink $\dagger$. Letter $a$ sends $1,\ldots,k-1$ to the sink and fixes $0,k$. Both fix the sink. A blank acts as identity. For arbitrary overwrites this system satisfies
\[
           h_t=\ind_{\{t\ge k\}},\qquad R_t=0
\]
for every fixed $t$ and every iid source of full support.

Indeed any word containing $b$ powers to the sink. The only idempotents are identity, $a$ and the constant sink. Identity requires an all-blank word, and a sink sandwich is constant. Words of product $a$ have no $b$. For fewer than $k$ overwrites the $a$-sandwich is $a$ if there are no forced increments, and the sink otherwise. Thus no witness exists. With $k$ edits take an arbitrary word of blanks and $a$'s. To read slot $i$ for $2\le i\le n-k+1$, force $b$ at $i-1$ and $i+1,\ldots,i+k-1$. The result from state zero is $k$ for a blank and the sink for $a$. This recovers $n-k$ bits. Conversely more than $k+t$ original increments force a constant sink profile. All other words number at most $2^n\sum_{j=0}^{k+t}\binom nj$, proving the upper rate. Such words are exponentially unlikely under the indicated sources.

\section{Deleting past positions}\label{sec:delete}
Suppose a blank letter acts as identity, and the sole nontrivial request is to replace a named position by that blank. This equals omission from the product. Consider the classical variety $\DA$ of finite monoids, defined by
\begin{equation}\label{eq:da}
            e x e=e,\qquad e=(xy)^\omega,\quad x,y\in M ,
\end{equation}
where $\omega$ is a common idempotent power. The equivalence with two-variable first-order logic on ordered words and related absorption identities are established results~\cite{kw,kw2,weis}. Our interest is what they imply for a stored history.

\begin{theorem}[One deletion decides the class]\label{th:del}
For a nontrivial generated monoid with a blank, exactly one alternative holds.
\begin{enumerate}
\item $M\notin\DA$. Even one deletion with fixed error below $1/2$ requires $\Omega(n)$ bits.
\item $M\in\DA$. For every fixed $t\ge1$ the exact cost is $\Theta(\log(n+2))$ bits. There is a mergeable construction with polynomial dependence on $t$. With public randomness, fixed error in $(0,1/2)$ per request and fixed $t$, a constant number of message bits suffices.
\end{enumerate}
\end{theorem}
\begin{proof}
Suppose there is no one-deletion witness in Theorem~\ref{th:worst}. For any word $w$ of idempotent product $e$ compare $w$ followed by a blank with $w$ having a blank inserted immediately before position $i$. Delete position $i$ of both. Then $e\phi(w\setminus i)e=e$. This extends to every subsequence by induction. Before the next deletion, surround the current subsequence by two intact copies of $w$. The new product is $e$, and the extra external copies collapse by idempotence. Apply this to a word representing $(xy)^\omega$ and keep only the first factor representing $x$. This gives~\eqref{eq:da} and proves the first alternative by contraposition. A lone letter of product different from $1$ among blanks can be located from exact one-deletion answers, giving the logarithmic lower bound.

For the constructive upper bound use the classical ranker characterization~\cite[Theorem 3.8]{weis}. For some fixed $r$ the product is determined by which of a finite list of searches succeed and the relative order, including equality, of their endpoints. Indeed each product fiber is recognized by $M$ and hence definable in two-variable order logic. Use all searches up to the common required depth $r$. A search starts just outside the word on the appropriate side and moves strictly right or left to the next occurrence of a specified symbol at each step. A missing occurrence ends the search in failure.

For deletion we may physically remove the named letters, since the product does not change on replacing them by blanks. At each instruction explore all of its first $t+1$ possible matches from the current position. Retain the union of positions visited, with symbols and original addresses in increasing order. There are at most $C(t+1)^r$ positions. For every deletion set, each true next match is in this list, and taking a subsequence cannot create a match after failure. Hence all required endpoint relations survive. Multiplying the retained letters after deletion gives the requested transition.

To merge two adjacent lists, concatenate in global address order and repeat the pruning. Every visit into a child from outside starts from one boundary and requires a skip count within the child of at most $t$. Every subsequent instruction while inside the child is included in its own exploration. Skipped candidates are present because smaller skips were explored. This also preserves a failed attempt with too few candidates. Therefore the enlarged family of searches itself is preserved by the two child lists and repruning gives the same result as on the raw concatenation. The independent skip allowance avoids charging a deleted letter twice when the search reverses direction.

For a shorter message, replace addresses by pairwise independent public hash labels. Remove every entry whose hash matches a requested address. For a fixed request the actual successful steps of the unbranched searches on the word after deletion visit at most a fixed $C'$ positions in total. None is actually deleted. A range of size at least $C't/\eps$ protects them all with probability $1-\eps$. Additional erroneous deletions cannot change any of those walks. The ordered symbols and tags use $O_{M,\Alphab,\eps}((t+1)^r\log(1+t))$ bits. This excludes the independent public tape. Pruning ignores the hashes, and merging assumes global addresses were used at ingestion. No claim is made for a request chosen after examining the hashes.
\end{proof}

The blank assumption is substantive. With just one letter that toggles a bit, the updated parity after omission is determined by length and the number of omissions, even though the two-element group is outside $\DA$. If an omitted letter's \emph{value} is supplied, even general abelian-group products can be corrected by dividing out its contribution.

\subsection{Every polynomial power of the budget occurs}
Here $t$ can grow. Consider a chain with waiting states $1,\ldots,d$ and two absorbing outcomes L and R. State $j<d$ advances one step on its own marker $a_j$ and waits otherwise. The final waiting state $d$ waits for L or R, then moves to that outcome. Include a blank. The product describes all starting states. The chain belongs to $\DA$. Each transition moves upward or stays put in the reachability order. For $e=(xy)^\omega$, a state in the image of $e$ is fixed by $xy$ and therefore by $x$, proving $exe=e$.

\begin{theorem}[A sharp hierarchy]\label{th:rank}
Fix $d$ and $1\le t\le n$. Put $K_*=\min(n,t^d)$. The minimum worst-case message lengths in bits for the chain are
\begin{align*}
 \text{exact}\quad&\Theta_d\big(K_*\logb(1+n/K_*)\big),\\
 \text{public coins, error }\eps\in(0,1/2)\quad&
 \Theta_{d,\eps}\big(K_*\logb(1+\min(t,n/K_*))\big).
\end{align*}
\end{theorem}
\smallhead{Proof idea.}
A forward search has a finite budget of skipped matches. Counting its possible endpoints gives the storage upper bound. To show this is tight we make separate endpoints carry separate choices, using deletion requests to reach a particular leaf and then resolve its position.

\begin{proof}
Retain each position that can trigger a transition from any start under some permitted deletion set. The number retained is bounded by
\[
 m\le\min\left(n,\sum_{\ell=1}^d(d-\ell+1)\binom{t+\ell}{\ell}\right)=O_d(K_*).
\]
Indeed an $\ell$-step successful search specifies $\ell$ nonnegative skip counts of sum at most $t$. The searches advance only to the right. This counting bound on the final pivots of witness tuples also follows by minimum-weight representative families~\cite[Theorem 3.7]{repr}, weighting tuples in lexicographic order. It alone does not give a storage lower bound. All actual transitions remain, so the pruned word gives a correct answer. Pruning locally, concatenating and repruning preserves the same list since any state arriving in the next piece is among the starts considered there.

Positive gaps between successive locations can be coded in at most $1+2\logb g$ bits per gap $g$ by a gamma code. For $m>0$ concavity gives $O_d(m\logb(1+n/m))$ bits plus an $O(\log(n+2))$ header. Using the public hashes of Theorem~\ref{th:del} instead, only a count bounded in terms of $t,d$ needs to be specified. There are at most $d^2$ true transitions across all starts on a given request. Take the cheaper of the two codes.

\smallhead{Addressing a leaf by deletions.}
Put $u=\min(t,n^{1/d})$, so $K_*=u^d$. When $u<4d$, the lone-position lower bound and an arbitrary unknown terminal sign suffice. Otherwise set $B=\lfloor u/(2d)\rfloor$. Use an ordered tree of depth $d$ and branching $B$. Write it in depth-first order. A child at depth $j<d$ consists of $a_j$ followed by its children. A leaf is a bucket of $g$ consecutive positions with one live terminal symbol and the rest blank. There are $B^d=\Theta_d(K_*)$ leaves. For $g\le n/K_*$ the length is at most $dgB^d\le n$. Pad with blanks.

To reach a specified leaf from state 1, delete just the root symbols of its earlier siblings at each level along the path. Skipped subtrees contain no copy of the marker sought at their root level. This uses at most $d(B-1)\le t/2$ deletions. The only variable addresses needed are those of earlier leaves. For $g=1$ put independent bits at the leaves. The random access bound gives the required linear dependence on their count.

For larger buckets use alternating signs L and R globally across the leaves. With exact storage take $g=\lfloor n/K_*\rfloor$. Two assignments of positions that differ first at one leaf share its addressing request. Additionally delete the position occupied in the first assignment. It advances to the opposite sign or an unfinished state, while the second assignment yields the intended sign. This distinguishes $g^{B^d}$ profiles.

For the randomized bound take $g$ the largest power of two at most $\min(t,n/K_*)$. If $g\ge2$ choose independent uniform offsets in each bucket. Given earlier offsets one can form the addressing request. To recover any bit of the selected offset delete also the $g/2$ positions in its bucket where that bit is set. The outcome tells whether the live symbol was deleted. This is a legal request fixed by the preceding data and the bit requested, independent of the public randomness. Binary Fano for each offset bit conditional on earlier offsets, then the entropy chain rule, give at least
\[
           B^d\,\logb g\, (1-\bent(\eps))
\]
bits. This use of earlier offsets is the augmented indexing argument~\cite{aug}. Combining with arbitrary unknown terminal signs covers the endpoints of the claimed bounds.
\end{proof}

\smallhead{A linear-time compiler for the chain.}
Keep a counter $c_j$ per waiting state, all initialized to zero. Before a token, $c_j$ is the least number of deletions needed to still be waiting at $j$, minimized over initial states and capped at $t+1$. On a symbol accepted at stage $j$ let $a=c_j$. Keep its position and symbol if $a\le t$. If $j<d$ reduce $c_{j+1}$ to $\min(c_{j+1},a)$. Finally put $c_j=\min(t+1,a+1)$. These are exactly the two options, accepting the symbol or deleting it to keep waiting. No other waiting state can be affected by that letter. The cost is $O(n+d)$ including initialization, with $d$ small counters and the output list. The bound concerns a given chain. It does not identify an optimal exponent for all of $\DA$.

\section{One representation for several memory budgets}\label{sec:nest}

Suppose a service stores one message but may later discard its final bits. The shorter message need only answer a smaller family of questions. Might it still reveal details that none of its own questions can distinguish? Counting bits only at the largest budget misses this distinction.

Use fixed budgets $t_1<\cdots<t_p$ and abbreviate $C_i(w)=\prof_{t_i}(w)$, $N_i^*(n)=N_{t_i}(n)$ and $h_i^*=h_{t_i}$. Each finer profile has a unique coarser parent by restriction. Define
\[
 F_{ij}(c)=|\{C_j(w): C_i(w)=c\}|,\quad
 F_{ij}(n)^{\rm max}=\max_c F_{ij}(c),\qquad
 f_{ij}=\limsup_n \frac{\logb F_{ij}(n)^{\rm max}}n .
\]
In this section the argument $c$ denotes a profile at the length in question. Write $Y_i$ for the literal prefix of length $b_i(n)=nB_i+o(n)$ of the common codeword. With independent public randomness $U$, impose
\begin{equation}\label{eq:leak}
 \sup_{c,\ \mathcal L(W):\, C_i(W)=c\ {\rm a.s.}}
       I(W;Y_i\mid U)\le nL_i+o(n).
\end{equation}
This measures extra information inside a class on which the released answers agree. For a deterministic encoder the left side is the logarithm of the largest number of distinct prefixes assigned within one class. It is a single-release condition. It says nothing about a joint record of successive states or about hiding anything already inferable from the allowed answers.

\begin{theorem}[Rates for literal prefixes]\label{th:nest}
The nonnegative rates for vanishing worst-case per-request error at each level are exactly
\begin{equation}\label{eq:rates}
 B_1\le\cdots\le B_p,\qquad
 B_j\ge h_j^*,\qquad B_j-B_i+L_i\ge f_{ij}\quad(i<j).
\end{equation}
They are attained by exact deterministic codes with $O(\log(n+2))$ extra bits over the specified linear prefix lengths. A zero disclosure allowance can be met exactly. These statements concern actual prefix lengths with limiting rates. For upper budgets, seek rates satisfying~\eqref{eq:rates} below those budgets.
\end{theorem}

\smallhead{Proof idea.}
Work backward from the finest answers. A class needs enough prefix slots to accommodate all its children, and a choice among those slots is exactly the information that a deterministic code can disclose within that class (Figure~\ref{fig:slots}). For the randomized converse we turn a large refinement class into many independent recoverable choices without changing the coarse profile.

\begin{proof}
\smallhead{Constructing the code.}
Let $s_p(c)=1$ for each finest profile. For given integer lengths work backward by
\[
 s_i(c)=\left\lceil 2^{b_i-b_{i+1}}
             \sum_{d\,:\, d\text{ has parent }c}s_{i+1}(d)\right\rceil .
\]
One slot means one distinct prefix. Siblings require disjoint slots since some query separates them. Each slot at level $i$ permits precisely $2^{b_{i+1}-b_i}$ extensions, so the formula gives the minimum. Conversely if $\sum_c s_1(c)\le 2^{b_1}$, assign that many slots and pack the children recursively into their extensions. This is an exact code with at most $\logb s_i(c)$ bits of extra information inside class $c$. The recursion is valid for arbitrary nested finite functions. Expanding the ceilings gives
\begin{equation}\label{eq:ceil}
 s_i(c)\le1+\sum_{j>i} 2^{b_i-b_j} F_{ij}(c),\qquad
 2^{-b_1}\sum_c s_1(c)\le\sum_j 2^{-b_j}N_j^*(n).
\end{equation}

\smallhead{The exponent of the largest class.}
Build a trimmed deterministic synchronous automaton for pairs of lexicographically least representatives at levels $i$ and $j$ with identical level-$i$ profile. Regularity follows as in Theorem~\ref{th:worst}. At fixed first word, the count of accepted second words equals the refinement count for that coarse representative, or zero for a nonrepresentative. Let $D(q,u)$ count second words that, paired with a fixed nonempty first word $u$, label a loop at state $q$. Then
\[
                  f_{ij}=\sup_{q,u:D(q,u)>0}
                    |u|^{-1}\logb D(q,u).
\]
Repeating arbitrary loop choices between fixed entrance and exit paths gives one inequality. For the other, split an accepting path on a fixed first word at changes of strongly connected component. There are polynomially many choices of cut positions, endpoints and crossing edges. Within each component add a fixed bounded-length return path from exit to entry. Distinct second words yield distinct loops on a common extended first word. Thus if the supremum is $\alpha$, the count is at most $(n+2)^C2^{n\alpha}$ for a fixed $C$. The same argument with a dummy first tape bounds $N_j^*(n)$ by a polynomial times $2^{nh_j^*}$.

This exponent is a standard matrix quantity. Put $(A_a)_{qr}=\#\{b:q\xrightarrow{(a,b)}r\}$. Then $D(q,u)$ is a diagonal entry of the product indexed by $u$, and $2^{f_{ij}}$ is the joint spectral radius of these nonnegative matrices~\cite{bui}. Positivity of $f_{ij}$ is the classical exponential ambiguity condition~\cite{amb}. It can be checked by following two paths on the same first tape from a common state back to itself, recording any second-tape disagreement. For quantitative bounds let $d$ count states and $M_m$ be the maximum entry of a length-$m$ product restricted to a single strongly connected component, maximizing also over components. Then
\[
 \frac{\logb M_m}{m+d-1}\le f_{ij}\le\frac{\logb(d M_m)}m .
\]
Close a maximizing path by at most $d-1$ edges for the lower bound. For the upper bound repeat a loop arbitrarily often, splitting it into pieces of length $m$ with at most $d$ endpoint choices each and one bounded remainder. The interval shrinks to zero width. The coding issue is whether this counting exponent remains necessary when different requests can fail on different random seeds.

Now use $b_i=\lceil nB_i\rceil+iK_0\lceil\logb(n+2)\rceil$ for sufficiently large fixed $K_0$. By~\eqref{eq:rates} and the polynomial bounds, the right side of the second inequality in~\eqref{eq:ceil} is at most one. The sum after the initial one in the first inequality is at most $2^{\lfloor nL_i\rfloor-1}$. Integrality gives a single slot when $\lfloor nL_i\rfloor=0$, and at most $2^{\lfloor nL_i\rfloor}$ slots otherwise. This proves achievability.

\smallhead{The converse for randomized answers.}
Separate counting is insufficient because only individual questions must be answered with small error. Fix $D=D(q,u)\ge2$ and write $l=|u|$. Repeat the loops $s$ times with independent choices and thin to at least $D^s/|M|$ second words sharing a product $a$, fixed on a subsequence. Concatenate $r$ independent retained words with $a^r=e=e^2$. As before, pad each resulting loop on both sides by $t_j+1$ copies of a fixed earlier loop of second product $e$. This yields $K\ge (D^s/|M|)^r$ loops with the same first tape and second words $w_z$ of common length $b=rsl+O(1)$. Let $x,y$ be the second tapes of fixed access and exit paths.

Take independent uniform indices $Z_1,\ldots,Z_H\in[K]$. The history
\[
                      W=xw_{Z_1}\cdots w_{Z_H}y
\]
lies in a single coarse class since the entire first tape is fixed. The words $xw_z y$ are distinct fine representatives. For each pair choose a separating test on a single-block word. Its answer is $P e T_z e S$ where the two $e$'s designate intact guard copies. Exterior products $P,S$ may themselves include marks, as may the other guard copies inside $T_z$.

To simulate the test for block $a_0$, apply the marks for $P$ at the entrance and on the outer left guards of the \emph{first} block. Place the marks for $T_z$ on the selected block, and those for $S$ on the outer right guards of the \emph{last} block and the exit. These sets are disjoint even at an endpoint. Between $P$ and the tested middle all inserted whole loops and untouched guard copies have product $e$, with at least one such factor. The same holds on the right. Hence the answer is exactly $P e T_{Z_{a_0}}e S$, with no extra marks. Dropping exterior marks without this simulation could lose a distinction.

For each fixed family the separating list is finite. As $H\to\infty$, Fano and conditional entropy subadditivity imply
\[
 H(\logb K-o(1))\le I(W;Y_j\mid U)
       \le n L_i+o(n)+b_j(n)-b_i(n),
\]
where the leftmost $H$ denotes the number of blocks. The upper bound uses literal nesting and~\eqref{eq:leak}. Divide by $n=Hb+|x|+|y|$, then let $H$ and subsequently $s$ tend to infinity. Take the loop supremum. The individual lower bounds are Theorem~\ref{th:worst}.
\end{proof}

\subsection{An arbitrarily large cost for identical coarse representations}
We give one system with $p$ levels, each requiring one bit per letter in isolation. At zero extra information, the final level of a literal prefix code requires $p$ bits per letter. Thus the cost does not follow from adding up independently necessary payloads.

Each letter carries a mode $j\in\{1,\ldots,p\}$ and a symbol from $\{0,1,\#\}$. The sole nondefault action sets the symbol to $\#$ without changing mode. The empty word acts as identity. A mixed word or a mode-$j$ word with more than $j$ markers has absorbing value $\bot$. For any other nonempty word store the mode, number of markers, lengths of leading and trailing marker runs, first digit if present, and digit immediately after a run of $j$ markers if present. There can be at most one such digit. This is a monoid. In a concatenation check overflow, merge end runs across an all-marker factor and test whether the left trailing and right leading runs together have length $j$ followed by a digit. These rules compute exactly the summary of the concatenation, hence are associative.

Use $t_j=j$. At each positive level the number of profiles is at most $2^n$ times a polynomial, since the only histories of interest have a bounded number of markers and a single mode. For the lower bound in mode $j$, use digit-only words with the first $j$ digits fixed. Every lower level has a common profile on this set. Fewer than $j$ markers cannot expose the special digit, and the first unmarked digit is among the fixed ones. But $j$ consecutive marks immediately before any later position expose its bit. Thus $h_j^*=1$ and $f_{ij}=1$ for all $i<j$. By Theorem~\ref{th:nest} the minimum final rate is
\[
                 1+\sum_{i=1}^{p-1}(1-L_i)_+ .
\]
With exactly zero disclosure at each finite length, two words agreeing on the allowed answers must have identical deterministic prefixes. With unconstrained side information a single rate-one representation suffices at every level.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.93cm,y=1cm,every node/.style={font=\scriptsize}]
\node[navy] at (3,1.88) {\textbf{One coarse answer class}};
\foreach \x in {1.1,4.9}{
\draw[navy] (3,1.58)--(\x,.95);
\foreach \d in {-.54,.54}{
\draw[navy] (\x,.84)--(\x+\d,.21);
\fill[pine] (\x+\d,.21) circle (3pt);}
\draw[navy,fill=navy!9,rounded corners=1pt] (\x-.53,.74) rectangle + (1.06,.33);}
\node[navy] at (1.1,.9) {slot 0};\node[navy] at (4.9,.9) {slot 1};
\node[pine] at (3,-.17) {Four refinements with one extra bit};
\draw[navy!20] (6.6,-.4)--(6.6,2.08);
\node[navy] at (10.1,1.88) {\textbf{Zero extra disclosure}};
\foreach \x in {7.8,9.35,10.9,12.45}{
\draw[navy] (10.1,.93)--(\x,.21);
\fill[pine] (\x,.21) circle (3pt);}
\draw[navy] (10.1,1.58)--(10.1,1.13);
\draw[navy,fill=navy!9,rounded corners=1pt] (9.38,.76) rectangle +(1.44,.36);
\node[navy] at (10.1,.94) {one slot};
\node[pine] at (10.1,-.17) {Four refinements need two extra bits};
\end{tikzpicture}
\caption{One prefix slot with $k$ more bits has $2^k$ extensions. On the left, choosing the slot can disclose a bit beyond the coarse answers. Requiring identical coarse strings forces the right tree. In the $p$-mode example a different class can force this full increment at every refinement, giving final rate $p$ at zero leakage.}\label{fig:slots}
\end{figure}

\smallhead{What truncation means.}
If arbitrary recoding is allowed, simply restrict a fine profile and rank the resulting coarser one. This removes the extra cost. Without the disclosure condition one can also support literal truncation during streaming at the individual rates. Use a fixed block size, store completed blocks' code segments grouped by level and a common raw unfinished block at the front. Every new block can compute all segments even when only some will be retained. Shrinking discards final segments, and future writes can continue without the discarded history. Taking the block size large gives the rates. Codes of separate blocks can leak more than a single global profile. The disclosure-constrained theorem is a statement about final messages and does not give a bounded-work update rule with the same disclosure guarantee at every instant.

\smallhead{Context.}
Nested state dimensions already occur in MatMamba~\cite{mat}. Successive refinement of representations~\cite{refine}, history-independent data structures~\cite{hart} and zero-error coding with information leakage~\cite{leak} address closely related design issues. The condition here is the worst extra conditional information \emph{within an answer class}. The elementary prefix packing construction is distinct from the converse that transfers a worst refinement count to randomized sparse requests.

\section{What survives in a continuous recurrent state?}\label{sec:affine}
A finite transition table is unnecessary for several families of continuous recurrences. Here we ask for the \emph{terminal state at a public initial point}, with absolute norm error at most $\eps$. The decoder receives up to $t$ original addresses and the replacement maps, or a deletion instruction. Other maps stay unchanged unless we explicitly account for a finite convolution below. We charge final retained bits. Query computation may use exact real arithmetic. Simultaneous accuracy here means that on each input all its requests succeed together with probability at least $2/3$. Our upper bounds are deterministic.

\subsection{Uniform contraction and exact isometries}
For $h'=A_xh+b_x$ with $\|A_x\|\le\gamma<1$ and $\|b_x\|\le1$, put $R=\max(\|h_0\|,1/(1-\gamma))$. Every state has norm at most $R$. Replay from zero on a suffix of $W$ tokens with $R\gamma^W\le\eps$, using the true initial state if the whole word is held. Every overwrite leaves $W$ contractions in that suffix, so this works independently of the budget. For deletions retain $W+t$ original tokens, capped at $n$. The cost for a finite alphabet is linear in the retained length. For bounded real coefficients a fixed grid of uniform map error at most $(1-\gamma)\eps/2$ on the invariant ball, with projection back into it, suffices after choosing $W$ at tolerance $\eps/2$. Such truncation is closely related to stability arguments in~\cite{stable}. Deletion really can expose earlier information. Even a scalar reset $h'=x$ on bits allows recovery of each of the last $t+1$ bits by deleting a terminal run, when $t<n$.

\begin{theorem}[A fixed initial point under isometries]\label{th:iso}
For a finite alphabet of affine Euclidean isometries $F_x$ on $\mathbb R^d$, define
\[
   E=\{z:F_u(z)=F_v(z)\ \text{whenever }|u|=|v|\}
\]
using chronological composition. If $h_0\in E$, length alone suffices for all overwrites and deletions. Otherwise, for some fixed $\eps_0>0$, one overwrite or one deletion at any tolerance $\eps<\eps_0$ requires $\Theta(n)$ bits even at separate worst-case error probability $p<1/4$.
\end{theorem}
\begin{proof}
Let $E_0=\mathbb R^d$. To form $E_{i+1}$ require all one-letter images to agree and lie in $E_i$. This tests agreement through length $i+1$. The decreasing affine spaces stabilize by step $d+1$ since a strict nonempty inclusion reduces dimension and equality is a fixed point. If $E$ is nonempty each isometry maps it onto itself, by invariance and dimension. Distance to $E$ is constant along every trajectory.

Stack all residuals $F_a(F_w(z))-F_b(F_w(z))$ with $|w|\le d$ and letters $a,b$. Their common zeros are precisely $E$, by induction on length. If $h_0\notin E$, their maximum norm on each reachable state is at least a uniform $\Delta>0$. For nonempty $E$ use the least positive singular value of the stacked linear part on the complement of its kernel and the fixed positive distance. For empty $E$ the stacked affine image is closed and excludes zero.

Encode independent fair bits in blocks of length $d+1$. From the state at each block start choose a deterministic witness $(w,a,b)$ with gap at least $\Delta$. Write $w$, then $a$ or $b$ according to the bit, padding with fixed letters. Given earlier bits one knows the witness. Compare the clean answer to the answer overwriting the chosen letter by $a$. The suffix, though selected using the original bits, is identical in both evaluations and preserves the gap. The true distance is zero or at least $\Delta$. For deletion use length $d+2$ and put a fixed $a$ immediately after the chosen letter. Compare deleting the chosen letter with deleting that $a$.

At tolerance below $\Delta/4$ these comparisons recover each bit with error at most $2p$. The request may depend on earlier bits since the bound holds for each word and each fixed request. The entropy chain rule and binary Fano yield at least $\lfloor n/(d+2)\rfloor(1-\bent(2p))$ bits. The raw word suffices. On $E$, compute from any word of the edited length.
\end{proof}

\smallhead{Boundary examples.}
Two noncommuting rotations can both fix the initial point zero. Conversely the identity and a quarter turn from a nonzero planar state have a linear cost. Individual spectral radii below one also fail to imply forgetting. For $A=e_2e_1^\top$ and $B=e_1e_2^\top$ both matrices are nilpotent of norm one. Alternate $A,B$ from zero, adding a bit times $e_2$ on each $A$ and zero on $B$. Each pair adds a bit to the perfectly retained first coordinate. A single overwrite keeping $A$ and zeroing its write reveals the original bit by comparison. For an orthogonal direct sum of an isometric and a uniformly contracting block without coupling, the preceding two results apply separately.

\subsection{Selective gates and the size of a write}
A gate of one is a blank only if its write vanishes. The recurrence $h'=h+x$ on bits allows one overwrite to read any bit by subtraction. Even $g=1-1/n$ with write $x$ gives every bit weight at least $e^{-1}$ for $n\ge2$. Instead consider a fixed number of scalar channels and a fixed number of parameters, with known bounded initial values and derivatives. In each channel at the parameter of interest assume
\begin{equation}\label{eq:comp}
 h'=g h+b,\quad 0\le g\le1,\quad \alpha=1-g,\qquad
 |b|,\ \|\nabla b\|,\ \|\nabla g\|\le C\alpha ,
\end{equation}
where $C\ge1$ is fixed. The bounds include replacement tokens. State-only recovery needs just the bound on $b$. We call $\alpha$ the mass of the token in that channel.

\begin{theorem}[Simultaneous storage for selective updates]\label{th:gate}
For $1\le t\le n$ and fixed sufficiently small tolerance, worst-case storage over the class~\eqref{eq:comp} with real token values is
\[
 \Theta_\eps\!\left(t\logb(1+n/t)+t\logb(2+\logb t)\right)
 \quad\text{bits}.
\]
For a fixed finite time-homogeneous alphabet the sharp worst-case order over systems is $\Theta_\eps(t\logb(1+n/t))$, with constants depending on the system. The orders hold for state reconstruction and for joint reconstruction with its parameter derivative. They also apply to the gradient alone of a terminal binary logistic loss on one channel. Lower bounds use simultaneous success and deletions alone, or overwrites alone.
\end{theorem}

\smallhead{Proof idea.}
A suffix is safe when it retains enough total mass after its $t$ strongest contractions are removed. Only a bounded amount of other mass then needs to be indexed. Group the weak writes and round each group at its own scale. Later untouched groups damp the rounding errors. A packing across many different scales shows why a continuous alphabet can cost more than the sparse addresses alone.

\begin{proof}
\smallhead{Controlling actual derivatives.}
The derivative $J=\nabla h$ obeys $J'=gJ+h\nabla g+\nabla b$. In the norm $\|(h,J)\|=\max(|h|,\|J\|/(2C))$ the augmented affine map $Fz=Pz+v$ satisfies
\[
 \|P\|\le1-\alpha/2,\qquad \|P-I\|\le3\alpha/2,\qquad \|v\|\le C\alpha.
\]
The ball of radius $R\ge2C$ containing the initial point is invariant. Each token displaces points in it by at most $B\alpha$, $B=3R/2+C$. A piece of mass $u$ has Lipschitz constant at most $e^{-u/2}$ and displacement at most $\min(2R,Bu)$. A smooth terminal loss with bounded first and second derivatives on this domain has gradient $\partial_\theta\ell+\partial_h\ell\,J$, Lipschitz in $(h,J)$. Choose a fixed internal tolerance $\eta$ small enough for the requested output.

\smallhead{Trimming.}
Work per channel. Scan from the end until the total mass minus its largest $t$ terms reaches $L=2\ln(6R/\eta)$ or the word ends. When a prefix is dropped, unchanged tokens in the suffix retain at least $L$ mass after any allowed edit. Starting the suffix from zero therefore costs at most $2R e^{-L/2}\le\eta/3$. Use the true initial point when the whole word is included. For a finite alphabet it suffices to store the last $t+\lceil L/\alpha_{\min}\rceil$ positive-mass addresses and symbols, or all if fewer exist. Here $\alpha_{\min}$ is the smallest positive mass. Zero-mass maps are identities and a query supplies any replacement even at a skipped address. A channel with no positive masses is trivial. If all active gates are at most $\gamma<1$, this retains $O(t+\log(1/\eta)/(1-\gamma))$ events.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.94cm,y=1cm,every node/.style={font=\scriptsize}]
\node[navy] at (2.3,1.78) {\textbf{Ranker at depth two}};
\foreach \x in {1.1,3.5}{
\draw[navy] (2.3,1.4)--(\x,.77);
\foreach \d in {-.52,.52}{
\draw[navy] (\x,.77)--(\x+\d,.11);
\fill[clay] (\x+\d,.11) circle (2.6pt);}
\fill[pine] (\x,.77) circle (3pt);}
\fill[navy] (2.3,1.4) circle (3pt);
\node[pine] at (.65,.9) {$a_1$};\node[pine] at (3.94,.9) {$a_2$};
\node[navy] at (2.3,-.33) {Two candidates per step};
\draw[navy!20] (4.95,-.54)--(4.95,1.97);
\node[navy] at (9.3,1.78) {\textbf{One selective channel}};
\draw[navy!50,->] (5.65,.51)--(13.1,.51);
\foreach \x in {5.8,6.3,...,12.8}{\fill[navy!30] (\x,.51) circle (1.6pt);}
\foreach \x in {6.3,7.3}{\fill[navy!30] (\x-.1,.51) rectangle +(.2,.6);}
\foreach \x in {8.8,10.8,12.3}{\fill[pine] (\x-.1,.51) rectangle +(.2,.6);}
\draw[clay,thick] (10.55,.61)--(11.05,1.06) (10.55,1.06)--(11.05,.61);
\draw[clay,dashed] (8.35,.15)--(8.35,1.3);
\node[clay] at (7.05,.16) {discard};
\node[pine] at (10.65,.16) {retain three active steps};
\node[navy] at (9.32,-.33) {After one deletion, two contractions survive};
\end{tikzpicture}
\caption{Two different pruning arguments at $t=1$. The ranker in Section~\ref{sec:delete} explores both possible matches at each step, allowing independent skips. On the right, each bar has the same positive mass and every dot alone is an identity. Two surviving bars suffice in this illustration. A gate with a nonzero write cannot be skipped merely because $g=1$.}\label{fig:prune}
\end{figure}

\smallhead{Continuous inputs.}
Adding one token increases trimmed mass by at most one. Thus outside the largest $t$ terms the retained mass is at most $L+1$. Make those $t$ exceptional tokens singletons, as well as every other token with mass greater than $\delta=\eta/(3Bt)$. Greedily group each remaining run into consecutive pieces of mass at most $\delta$. Adjacent greedy pieces in a run sum to more than $\delta$, so the total number $M'$ of pieces is $O(t+(L+1)/\delta)=O_\eta(t)$. In any edited piece apply just the supplied replacement maps in order, omitting all other tokens there. For a singleton this is exact. All remaining omissions together cost at most $tB\delta\le\eta/3$ by nonexpansion.

\smallhead{Precision.}
For an untouched piece of mass $u$ set $r=\min(u,1)$. Its affine displacement from identity has coefficients $O(r)$, by evaluating at zero and scaled basis points of the ball. Store a dyadic scale between $\max(r,1/M')$ and twice that value. Round each displacement coefficient on a grid of mesh $\xi$ times the scale and project outputs back to the ball by clipping the scalar and projecting the derivative onto its Euclidean ball. This projection is nonexpansive in the chosen norm. The uniform error is at most $C_1\xi(r+1/M')$. Propagate errors through the \emph{exact} later maps of the modified sequence, replacing pieces in chronological order. With $V_j$ the mass of later untouched pieces,
\[
 \sum_j \min(u_j,1)e^{-V_j/2}
 \le \frac{\sum_j(1-e^{-u_j/2})e^{-V_j/2}}{1-e^{-1/2}}
 \le \frac1{1-e^{-1/2}}.
\]
The numerator telescopes. The terms from $1/M'$ sum to at most one. Fixing $\xi$ sufficiently small gives error at most $\eta/3$. Each scale needs $O(\log(2+\log M'))$ bits and each rounded coefficient $O_\eta(1)$. Encoding the piece starts as a subset of $[n]$, including the count, costs $O_\eta(t\log(1+n/t))$ bits by binomial counting. This proves both upper bounds.

\smallhead{Two packings in one scalar system.}
Take $h_0=0$, $h'=(1-\alpha)h+\theta\alpha$ and $\ell(h)=\ln(1+e^{-h})$. At $\theta=0$ every state vanishes yet the gradient is $G=-\tfrac12(1-\prod_i(1-\alpha_i))$. At $\theta=1$ the state equals $-2G$. First place unit masses on any subset of size $\min(t,\lfloor n/2\rfloor)$ and zeros elsewhere. Deleting that subset, or overwriting it by zeros, isolates its word with gradient gap $1/2$. This gives the address term.

For large $t$ use the last $t$ positions with masses $2^{-j}$ for $1\le j\le q=\lfloor(\logb t)/2\rfloor$, zeros elsewhere. Greedy Hamming packing at minimum distance $\lceil t/4\rceil$ gives at least $q^t/(2^t q^{t/4})$ words. Orient any pair so that at least $t/8$ positions have larger mass in the first. Some first-word level $j$ occurs at least $t/(8q)\ge2^j$ times there. Keep $m=2^j$ such positions and delete or zero the rest of the coding region. The first product is $(1-1/m)^m\le e^{-1}$, the second at least $(1-1/(2m))^m\ge1/2$. Thus the gradient gap exceeds $1/16$. At $\eps\le1/64$, freeze all coins to make at least two thirds of either packing simultaneously successful. No two successful words can share a message. Taking the larger lower bound proves the sum up to constants.
\end{proof}

\smallhead{Relation to selective state-space models.}
In a scalar exponential discretization~\cite{mamba}, $g=e^{-a\Delta}$ and $b=(1-g)w/a$. If $a$ is bounded away from zero, $\Delta=\operatorname{softplus}(s)$ and $w,\nabla w,\nabla\log a,\nabla s$ are bounded, then $\|\nabla g\|\le (1-g)(\|\nabla\log a\|+\|\nabla s\|)$ because $\operatorname{softplus}'(s)\le\Delta$ and $x e^{-x}\le1-e^{-x}$. The product rule gives~\eqref{eq:comp}. For $b=\Delta w$ an additional upper bound on $\Delta$ suffices since $\Delta/(1-e^{-a\Delta})\le\Delta+1/a$. No minimum step size is required. Architectures such as gated linear attention~\cite{gla} may control writes and gates by different features. The bounds must be checked for the actual maps.

\subsection{A deletion certificate on a pretrained Mamba-2 layer}\label{sec:mamba}
We test a concrete question. Given only a short suffix of token IDs, can one reconstruct the final state of the first selective layer after \emph{any} deletion of at most five original tokens? The first layer permits a check because its inputs are token-local before a width-four causal convolution. The convolution changes some neighbouring updates, so simply skipping the deleted maps would give the wrong edited state.

\smallhead{Setup.}
The checkpoint is \emph{state-spaces/mamba2-130m}~\cite{ssd}, revision 3a5aea0c25d0. The first $5\times16{,}384$ GPT-NeoX token IDs in the newline-joined WikiText-2 raw test split give five consecutive windows. Each starts from zero. The measured output is the collection of 24 head matrices of shape $64\times128$, before the terminal readout. For one head the checkpoint equations used here are
\[
         S_i=e^{-a\Delta_i}S_{i-1}+\Delta_i x_i b_i^\top .
\]
Here $a>0$ is fixed per head and $\Delta_i>0$ is computed from that token before convolution. Retaining a token preserves its step. Vectors $x_i,b_i$ come from the convolution followed by SiLU.

\begin{proposition}[Deletion-robust suffix]\label{pr:mamba}
For each input channel multiply its maximum absolute pre-convolution value over the window by its filter's absolute sum and add absolute bias. Let $X,B$ be the Euclidean norms of the corresponding caps for $x,b$ in one head. Write $K=XB(\max_i\Delta_i+1/a)$ for that head. In a suffix of $L>t+3$ original tokens, omit its first three indices and remove the $t$ largest remaining $a\Delta_i$ values separately per head. Let $s_h$ be the sum left for head $h$. After any at most $t$ deletions, replay from zero on the edited suffix with fresh convolution padding has joint Frobenius error at most
\[
                 \left(\sum_h 4K_h^2e^{-2s_h}\right)^{1/2}.
\]
If no shorter suffix passes the tolerance, retaining the entire window suffices.
\end{proposition}
\begin{proof}
The caps persist under any deletion and left zero padding because $|\mathrm{SiLU}(x)|\le|x|$. The inequality $\Delta/(1-e^{-a\Delta})\le\Delta+1/a$ gives a forward invariant Frobenius radius $K$ by induction. After the first three \emph{retained} suffix tokens, both convolutions agree at all further retained inputs. At that boundary the two states differ by at most $2K$ in each head.

Among the $L-3$ original positions following the first three, the aligned tail consists of at least $L-3-t$ positions. It is a subset because the fourth retained index cannot be earlier than the fourth original index. Its sum of positive decays therefore dominates $s_h$. Indeed for one head this lower bound is exact by keeping the first three and deleting the $t$ largest later terms. Different heads may have different minimizing sets. Multiplying by the remaining contractions and summing squared norms proves the bound.
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics[width=\linewidth]{mamba.pdf}
\caption{Five consecutive windows of 16,384 tokens. The recorded experiment conservatively skipped $t+3$ original positions before trimming another $t$. Open marks apply Proposition~\ref{pr:mamba} to the archived decays. Only the filled lengths were replayed. At each budget the 20 points on the right represent five windows and four deletion rules, horizontally offset for visibility.}\label{fig:mamba}
\end{figure}

\smallhead{Replay and independent recalculation.}
The retained lengths in the original double-precision replay used a conservative certificate omitting the first $t+3$ indices before trimming another $t$ terms. The four deletion sets were uniform without replacement, the first $t$ suffix tokens, the final $t$ tokens and the $t$ largest suffix decays for the head with smallest total window decay. All 60 comparisons were below $10^{-4}$ (Figure~\ref{fig:mamba}). The worst measured error was $1.300\times10^{-6}$ rounded upward. For $t=1,2,5$ the respective length ranges were $673$--$680$, $675$--$682$, $682$--$689$. Two bytes per ID and two for the suffix address amount to at most $1{,}380$ history bytes against $32{,}768$ for the original token array, a factor of at least $23.7$. Model weights, query addresses and replay workspace are excluded from both counts.

Recomputing the bound from the saved data with the sharper alignment argument yielded ranges $672$--$679$, $673$--$680$, $677$--$684$, or at most $1{,}370$ bytes. These shorter lengths are calculations only. We widened archived decay values by one float32 step in either direction and checked both the selected length and its predecessor using the recorded double envelopes. The algebraic guarantee is in real arithmetic. This sensitivity check does not enclose numerical errors in weight loading, exponentiation or matrix products.

\smallhead{Which resource changed?}
On the recorded T4 run median replay times by budget were about $66$ ms versus $3.1$ ms with input projections precomputed. A double-precision replay diagnostic measures a different workload from optimized cache verification~\cite{replay} or an exact product tree~\cite{pme}. The factor above compares retained token arrays. Replaying from a suffix exchanges work and error tolerance for storage. A deeper layer receives inputs that can change throughout the sequence. The proof therefore gives neither a multilayer bound nor a logit guarantee.

\subsection{What survives a full-depth replay?}\label{sec:depth}
To test whether a small first-layer error predicts a small output error, we held the weights and the five original windows fixed. We evaluated all 24 layers of Mamba-2 130M on a single NVIDIA A100-SXM4-40GB. We used explicit float64 state updates, the gated normalization and the tied embedding readout restricted to 50,277 tokens. All softmax comparisons exclude the eleven vocabulary padding rows. The release specifies tied weights, and we did not separately compare serialized head entries. The short direct recurrence, chunked calculation and split-prefix calculation agreed to $2.0\cdot10^{-13}$ in maximum logit error on the first 85 tokens. This internal test checks the scan implementations. It does not compare to a vendor kernel.

For $t=1,2,5$ remove the $t$ positions in an arithmetic progression of step 43 starting at 3701 or $16384-224$, counting from zero. Compare each final logit vector after deletion to full edited replay. The suffix lengths count positions before deletion. The primary endpoint fixed before execution was maximum absolute logit error at most $10^{-4}$. We also compared next-token distributions and the identity of the most likely token. For late edits we can start the last 4,096 positions from the exact unedited state after 12,288 tokens. Earlier edits invalidate this cache.

\begin{table}[ht]
\centering\small
\caption{Full-depth edit tests. TV is mean total variation from edited replay. The displayed standard error treats each of five windows as one unit. The counts for cached replay use only valid late edits. The last column gives median synchronized query time in ms.}\label{tab:full-depth}
\begin{tabular}{@{}lrrrrr@{}}\toprule
Method & Worst logit error & TV & Same top & Passes & ms\\\midrule
Keep old logits & 6.80 & $.0090\pm.0013$ & 30/30 & 0/30 & ---\\
689 from zero & 72.32 & $.3647\pm.0728$ & 24/30 & 0/30 & 54.5\\
4,096 from zero & 62.68 & $.3044\pm.0387$ & 18/30 & 0/30 & 149.2\\
4,096 from cache & $5.83\cdot10^{-13}$ & $<10^{-13}$ & 15/15 & 15/15 & 149.7\\
\bottomrule\end{tabular}
\end{table}

At 689 positions the maximum first-layer state discrepancy was only $1.03\cdot10^{-6}$, and at 4,096 it was below $8.4\cdot10^{-13}$. Yet both zero-start methods failed every output test. An upper layer can remember an earlier discrepancy even after inputs to that layer become very close. The unchanged control had smaller TV, KL and maximum logit error than both zero-start suffixes on every trial. Seven computed cached KL values were negative by at most $3.8\cdot10^{-16}$ from rounding. Their mean TV was .00021 on early edits and .01787 on late edits. Preserving the most likely token is an especially weak test here.

Full replay took a median 605.1 ms. Valid cached replay also required a median 444.6 ms prefix build and $38{,}780{,}928$ state bytes, plus 8,192 bytes for the suffix IDs. Median paired time including the build was 594.3 ms. The unchanged control assumes the old logits are already stored. Its 50,277 doubles alone take 402,216 bytes. It answers no general edit query exactly. Timings include the model computation on supplied IDs and exclude data acquisition, tokenization and edit-index construction. They are single synchronized measurements per case with a diagnostic implementation. The five adjacent blocks from one test split and two deterministic edit patterns support a counterexample to automatic transfer, not a population estimate or a serving-speed claim.

\section{Computational tests}\label{sec:tests}
We separated implementation checks of mathematical statements from prediction using fitted models. The former use no training. The latter use binary teachers and a prescribed family of features. Computations in this section ran on CPUs. The pretrained replay in Section~\ref{sec:mamba} used a GPU.

\subsection{Exhaustive systems and exact codes}
\smallhead{Readout and support checks.}
For 64 seeded 16-letter examples forbidding adjacent ones, we sampled pairs of transformations on three states and binary readouts, allowing deletion and an additional constant reset. Using four-letter blocks, one-letter end windows and budget two, 94 of 256 blocks passed the localized witness test. The others used raw fallback. We deliberately chose a different but equivalent representative wherever possible. Across 32,832 global requests the products changed 3,818 times and the readout never did. On the constrained threshold example we also checked all 1,024 supported length-ten histories at each $k=2,3,4$. For the overlap counterexample following Proposition~\ref{pr:xor}, the largest error count over 480 two-position overwrite patterns at length 16 was 42 of 65,536 words.

\smallhead{Rotation and alignment checks.}
From $(1,0)$ the planar identity and quarter turn gave 8,191 distinct one-deletion tables for the 8,192 words of length 13, even omitting the clean answer. The two constant words collide. From the origin all answers agree. On separate synthetic arrays we enumerated 11,154 deletion sets at lengths 5 through 13. For every head the minimum aligned sum equalled the trimmed sum of Proposition~\ref{pr:mamba}. This checks the discrete alignment calculation separately from the floating-point model outputs.

\smallhead{Policy matters.}
Enumerate the $27^2=729$ ordered pairs of maps on three states and give each a third, neutral symbol. Duplicates count. For each of three policies we computed the smallest cost of a distinguishing pair in the definition of $B_e$, first for all idempotents and then restricted to the minimal ideal. A swap interchanges the two letter labels at an addressed site, leaving blank fixed. The restricted test agrees with the source criterion. A difference of ratios gives two raw-$e$ blocks by the repetition trick of Theorem~\ref{th:single}. Conversely a distinguishing pair at a minimal idempotent rules out zero source rate by the flagged-block argument with that idempotent.

\begin{center}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
&\multicolumn{2}{c}{Any idempotent}&\multicolumn{2}{c}{Minimal ideal}\\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
Action & Cost 1 & No witness & Cost 1 & No witness\\
\midrule
Delete to blank &521&208&137&592\\
Overwrite with any symbol &521&208&137&592\\
Swap labels &630&99&102&627\\
\bottomrule
\end{tabular}
\end{center}
Two implementations agreed in all 2,187 cases. We replayed 2,048 finite certificates. No higher finite cost appeared at this size. In particular, deletion and overwrite had the same classification on this sample. Extrapolating that observation would miss the threshold family in Section~\ref{sec:worst}, checked separately for $2\le k\le12$. The 208 negative deletion cases were precisely those satisfying the $\DA$ identity.

\smallhead{Nested storage at finite length.}
For the three-mode example and $n=9$, enumerating all 59,049 pure-mode words suffices because mixed words add only the already present absorbing profile. We obtained 1,175, 1,955 and 2,459 profiles. For each cap we minimized the final bit count with ties broken by lexicographically smallest prefix lengths. The cap here is in \emph{bits per word}, at both shorter prefixes.
\begin{center}
\small
\begin{tabular}{@{}lrrrc@{}}
\toprule
Extra bits allowed & $b_1$ & $b_2$ & $b_3$ & Largest counts of prefixes within a class\\
\midrule
0 & 11 & 18 & 24 & $1,\ 1,\ 1$\\
1 & 11 & 17 & 22 & $2,\ 2,\ 1$\\
2 & 11 & 16 & 20 & $4,\ 4,\ 1$\\
Unrestricted & 11 & 12 & 12 & $64,\ 64,\ 1$\\
\bottomrule
\end{tabular}
\end{center}
For each length 3 through 9 we built the codes, truncated every finest codeword and decoded it at every level. An independent search over bit-string assignments gave the same feasibility decisions on 150 tiny instances.

\smallhead{Addressable scans.}
For the ordered scans of Section~\ref{sec:delete}, the one-pass list and raw replay agreed on 378,923 requests, including exhaustive short words, sparse words and branching examples. The script also verified merges and round trips through a byte codec using gamma-coded gaps. All 6,188 leaf addresses and 3,861 offset-bit tests worked on the respective budget trees at $d=5,t=12$. The gap code cost \emph{more} than packed raw letters on dense trees. On 96 window/budget pairs of projected mathematical texts it took 7,237 bytes against 16,020 for all nonblank positions and 147,456 for packed letters. The task was to find x, then y, then z, then the parity of the next decimal digit. All other symbols were blank. This tests sparse character frequencies only.

Full prefix and suffix products passed 141,654 single-deletion checks. They lose information for two deletions. After the first $d-1$ required markers, append either $LLLR$ or $L\cdot LR$, where the dot denotes blank. Every prefix and suffix product matches across the pair. Removing the first and third tail positions gives different answers.

\subsection{Passive learning with matched clean accuracy}
Let $E$ be the XOR of the bit following the first $00$ and the bit preceding the last $11$, with absent components zero. Let $H=E\oplus\text{parity}$. Both are regular labels. Both ends of a typical word contain redundant markers, shielding $E$ from interior edits. For $H$ this same shielding makes the forgotten interior especially consequential.

\smallhead{Design.}
Use iid fair bits. For each of four independent seeds, fit on 131,072 unedited words and evaluate 1,536 new words. Test both replacements at every address from the original stored state. At length 512 this gives 6,291,456 requests per teacher on 6,144 independent test words. Exactly half the requests have no effect. A promise that the bit changes would reveal the old bit.

Encode the first and last 12 bits as integers $a,b$. Accumulate $S_{ab}=\sum(2y-1)$ over training words having that pair. Normalize as $D_L^{-1/2}SD_R^{-1/2}$ with incident sample counts on the diagonals, replacing zeros by one. Use 48 alternating normalized matrix and transpose multiplications starting from random signs. Store the signs of the two resulting vectors, predicting one on agreement. This fit exploits the teacher's XOR structure. Pair lookup is a direct control. An optional feature choice tries ordinary and parity-corrected labels, selects with the last 256 training samples and refits. With the parity feature, keep original parity and update it only on visible changes. The sign tables cost 8,192 shared bits, plus one choice bit when selecting. Each word retains its two ends and, if selected, one parity bit.

The privileged controls instead know the two possible formulas and select between them on 32 passive examples. This selection was always correct. Their scalar is the selected function evaluated at encoding. The ends control adjusts this scalar by the change in the truncated pattern and, when appropriate, in visible parity. Replay keeps the entire word. We added the majority control \emph{after} the first results. It uses the scalar and 24 nearly equal block majorities in place of endpoints. It estimates the overwritten bit by its block majority and ignores pattern changes.

\begin{center}\small
\begin{tabular}{@{}llrrrr@{}}
\toprule
Label & Stored representation or fit & Bits & Clean & Mean edit & All edits\\
\midrule
$E$ & Pair lookup &24&49.84&49.85&0.00\\
$E$ & Sign factors &24&89.62&89.62&46.13\\
$E$ & Privileged scalar &1&100&99.41&0.00\\
$E$ & Privileged scalar and ends &25&100&99.83&52.49\\
$H$ & Sign factors with selection &25&89.62&51.86&0.00\\
$H$ & Privileged scalar and ends &25&100&52.28&0.00\\
$H$ & Privileged scalar and majorities &25&100&58.58&0.00\\
Both & Privileged replay &512&100&100&100\\
\bottomrule
\end{tabular}
\end{center}
Bits are per word, excluding shared parameters. Accuracies are percentages at length 512. The last column is the fraction of words for which the entire answer table was correct. Training and test words are paired between methods. The clean tie follows from using the same transformed labels and initialization after successful selection. Mean edit accuracy for the two indicated sign fits had across-seed standard deviations of 1.28 and 0.05 percentage points respectively. At length 128 the corresponding means were 89.24 and 57.35. Individual requests on a common word are dependent. In particular, the scalar's 99.41\% mean on $E$ conceals failure on every tested word under at least one request. It is also easy to understate performance on $H$ by storing no interior information.

\smallhead{How much room is left at 25 bits?}
For a uniform overwrite and an $m$-bit summary with $m+1\le n$,
\[
 \Pp(\text{correct on }H)
 \le 1-\bent^{-1}\!\left(1-\frac{m+1}{n}\right)+\frac7n ,
\]
with inverse on $[0,1/2]$. Give the original label as a free extra bit. XOR it with the predicted edited label and the new bit. This recovers the original bit unless the prediction fails or $E$ changes. The random access entropy bound gives the first two terms. The expected time to the end of the first $00$ in fair coin tosses is six by the two-state recurrence, plus one for the next bit. The other end is symmetric. Use the union bound and the probability $1/2$ of actually changing the chosen bit to obtain $7/n$. Thus the population bound here is about $64.55\%$. 
\smallhead{A sharper finite comparison.}
At $n=512$ and $m=25$ the best possible mean edit accuracy for the known hard teacher lies in $[61.72,62.89]\%$ if the clean answer must be exact. Without the clean requirement it lies in $[61.99,63.15]\%$. These are calculated bounds for uniform requests, allowing unrestricted computation and shared randomness. The lower endpoints come from a public random codebook.

Here are the details. Put $p_\Delta=\Pp(E\text{ changes})$ and $v_r=2^{-n}\sum_{i=0}^r\binom ni$. Define the standard random-code and ball-volume bounds~\cite{kostina,rac}
\[
 d_k=\frac1n\sum_{r=0}^{n-1}(1-v_r)^{2^k},\qquad
 a_k=\frac1n\sum_{r=0}^{n-1}(1-2^k v_r)_+ .
\]
Set $k=m-1$ if clean accuracy must be perfect, and $k=m$ otherwise. For optimal mean accuracy $A$ we have
\[
  1-p_\Delta-(1-2p_\Delta)d_k\ \le A\le\ 1-a_{k+1}+p_\Delta .
\]
For the lower bound form $Z_i=X_i\oplus H(X)$. Use a public book of $2^k$ independent fair words and store the nearest index to $Z$ in Hamming distance, breaking ties by first index. Also retain $H(X)$ if required. Predict the recovered coordinate XOR the supplied bit. For any fixed $X$ the mean fractional distance is $d_k$ by summing the minimum-distance tails. Each coordinate has that same error probability by symmetry of the translated book. A change of $E$ reverses correctness. This proves the first inequality.

For the other direction reconstruct $X_i$ by XORing the response with the replacement and the clean label. Supply the latter only if necessary. Fix coins and one replacement value for all addresses. The resulting reconstructions range over at most $2^{k+1}$ words. Their radius-$r$ balls cover at most fraction $2^{k+1}v_r$ of the cube. Summing the uncovered fractions bounds the expected fractional error below by $a_{k+1}$. Average over coins and replacement. A pattern change costs at most $p_\Delta$. We compute $p_\Delta$ by running two copies of the pattern automaton on each prefix, branching once to flip the selected bit. Divide the count of final disagreements by $2n2^n$ to include no-ops. At length 512 the value is $.005859375$ to nine decimals. Integer bounds with outward rounding give the displayed intervals.

For fixed $0\le D\le1/2$ the asymptotic rate for $H$ at mean error $D$ is exactly $1-\bent(D)$. Indeed $p_\Delta\to0$, and the two ball bounds converge to the same distance at fixed rate by the binomial exponent. The same rate works for maximum fixed-query error. Reserve $o(n)$ bits for growing ends of the word and the clean label, and code the input bits by the same random book. On the event of two disjoint markers with readable neighbors at each end, their stored bits give the exact change of $E$ under every overwrite. This event has probability tending to one, and the book has the same error probability at each site. The mean-error converse still applies.

\section{Interpretation and limits}
An ordinary recurrent state identifies histories that agree on continuations. A state meant to support correction must account for disagreements on edited histories too. For a fixed machine the family of permitted operations is therefore part of the statistical specification. The distinction persists if the machine is known exactly. It can even change the storage rate when \emph{every} allowed operation edits only one coordinate.

\smallhead{Which outside mathematics is essential?}
The quantitative approximation result uses~\cite{gl}. Its proof grades cube polynomials by degree after weighting by the square root of the absolute polynomial value, with zeros removed by a sign-preserving perturbation. The grade dimensions stay binomial. Multiplying the sign by parity turns sensitive edges into equal-sign edges. Between grades $r,s$ with $r+s<n-d$, the resulting sign multiplier has a zero block because parity reverses Fourier degrees. Squared block norms couple two binomial grades with a one-sided displacement constraint after reflection. This controls an anticommutator and hence the sensitive edges. What transfers here is a bound uniform in growing degree, combined with a repeated local witness giving linearly many sensitive positions in expectation.

The quantifier order in simultaneous tensor comparison~\cite{adelic} motivated a question in Section~\ref{sec:nest}. Can a single object serve every budget, with the order of the quantifiers fixed before the budget is chosen? In the present problem the constraint has an exact combinatorial form. A coarse codeword can have only so many distinct extensions. Our prefix result uses that fact and a simulation of sparse queries. It assumes no arithmetic conjecture or geometric regularity of learned features.

\smallhead{Boundaries and open questions.}
For an arbitrary regular readout, Theorem~\ref{th:readout} gives a spectrum formula even when the source has forbidden words. Computing that spectrum efficiently from an implicit transition system remains open. At fixed positive error the local block argument and the parity calculation solve different cases. The companion work~\cite{ordered} treats arbitrarily spaced edits of full products for full-support iid inputs. A corresponding general evaluation for constrained stationary sources and arbitrary readouts would have to account for correlations across queried regions.

For a continuous state, neither the individual spectral radii nor the presence of rotations alone settles retention. A classification beyond the controlled writes and invariant decompositions in Section~\ref{sec:affine} would have to track which states the input can reach. Certification through successive nonlinear layers is another open problem. For literal prefixes, the cost of requiring \emph{every} intermediate streaming state to obey~\eqref{eq:leak} remains unknown.

\smallhead{Reproducibility.}
The revised source and checkers integrate the earlier support, readout and affine analyses and the recorded frozen-layer experiment. The companion archive includes integer interval calculations, checkers, deterministic projections, training scripts, seed settings, policy witnesses, detailed tables and scope of the prior-work search. The statements here are mathematical arguments and finite computational checks. They have not been formally verified end to end.

\end{document}